\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\usepackage{enumitem,needspace,placeins,tikz}
\usepackage[font=small,labelfont=bf,labelsep=quad]{caption}
\definecolor{ink}{HTML}{15334B}
\definecolor{accent}{HTML}{006861}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Span}{span}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt,leftmargin=*}
\renewcommand{\sectionmark}[1]{\markboth{\S\,\thesection}{}}
\newcommand{\Mfam}{\mathsf{M}}
\newcommand{\Cfam}{\mathsf{C}}
\newcommand{\Ifam}{\mathsf{I}}
\newcommand{\Rfam}{\mathsf{R}}
\newcommand{\ph}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\Qmax}{Q_{\mathrm{max}}}
\newcommand{\articleTitle}{Orthogonal quantum Latin squares of maximal cardinality in every sufficiently large order}
\hypersetup{pdftitle={\articleTitle},pdfsubject={Combinatorial designs and quantum information},
pdfkeywords={Quantum Latin squares, transversal designs, orthogonal arrays}}
\newcommand{\articleByline}{Sergio Hernandez Lopez\\[2pt]{\small Independent researcher}}
\newcommand{\articleDate}{17 December 2026}
\newcommand{\archiveStatement}{The Lean sources and dependency manifest, the finite certificate, verification code, residual cases, selected logs and reproduction instructions are available at \url{https://github.com/droidosergioh/quantum-latin-maximal}. The README maps each claim to its evidence.}
\begin{document}
\thispagestyle{plain}
{\centering\LARGE\bfseries\color{ink}\articleTitle\par}
\vspace{8pt}
{\centering\normalsize\articleByline\par}
\vspace{2pt}
{\centering\small\articleDate\par}
\vspace{10pt}
\begingroup\small
\noindent\textbf{Abstract.}
A quantum Latin square of order $n$ has an orthonormal basis on each row and column. Its cardinality is maximal if all $n^2$ entries represent different rays. We prove that for every fixed $r\ge2$ there exist $r$ pairwise orthogonal squares of maximal cardinality in every sufficiently large order. Here orthogonality means that the cellwise tensor products form an orthonormal basis. We construct the squares on three factors, then combine arrays sharing a blank subsquare. An elementary sieve gives the explicit sufficient condition $n\ge2^{20}(2r)^{100}$. A sharper sieve gives a uniform lower bound of order $n^{5/114}$ on the largest family size. Conversely, we show that this size is at most $n/3$ and is $O(n\log\log n/\log n)$. For pairs we give explicit examples of orders 27 and 32, a direct argument for every order at least $5639$ and a finite certificate reducing this threshold to $1239$. We exclude orders two through nine by a combination of finite enumeration and subspace arguments. The minimum therefore lies between 10 and 27. It is exactly 27 within the three-factor model used for the construction. Lean proofs cover the polynomial threshold, the pair constructions including the bound $1239$, and both upper bounds.
\par\endgroup

\section{Introduction}

A classical Latin square arranges $n$ symbols in an $n$ by $n$ grid so that every row and column contains every symbol once. In quantum language the symbols can be represented by an orthonormal basis. Each state then occurs $n$ times. At the opposite extreme one can ask for a different state in every cell while retaining an orthonormal basis on every line. The extra difficulty in doing this twice is that the two states at a cell, taken together, must distinguish it perfectly from all the other cells.

Formally, a \emph{quantum Latin square} of order $n$ is an array $(v_{xy})$ of unit vectors in $\CC^n$ whose rows and columns are orthonormal bases~\cite{MV}. We count entries up to scalar phase, so the state of a cell is its one-dimensional complex subspace or \emph{ray}. A square has \emph{maximal cardinality} if it represents $n^2$ distinct rays. Throughout, \emph{maximal} refers to this property of each square. Two squares $v,w$ are \emph{orthogonal} if the vectors $v_s\otimes w_s$, indexed by cells $s$, form an orthonormal basis of $\CC^n\otimes\CC^n$~\cite{MV2}. Equivalently,
\[
                 \ip{v_s}{v_t}\ip{w_s}{w_t}=0
                 \qquad\text{for all distinct cells }s,t .
\]
For classical symbols this recovers the condition that each ordered pair occurs once.

Write $\Mfam_r(n)$ for the existence of $r$ pairwise orthogonal maximal squares of order $n$, and $\Cfam_r(n)$ for the existence of $r$ mutually orthogonal classical Latin squares of that order. We allow $\Mfam_r(1)$ and $\Cfam_r(1)$ as one-cell ingredients for every $r$. For $n\ge2$ let $\Qmax(n)$ denote the largest attainable family size, interpreted as zero if no maximal square exists. A support argument below proves finiteness.

For a single square, Zhang and Cao~\cite{ZCone} proved existence at composite and sufficiently large orders, and Zang, Zheng, Tian and Shan~\cite{ZZTS} gave a construction for every $n\ge4$. For several squares the product basis imposes a further restriction on every pair of cells. Lv, Zhang and Cao~\cite[\S5]{LZC} ask for the smallest order $n\ge2$ admitting an orthogonal maximal pair and whether all sufficiently large orders admit such a pair. Their constructions include order 64, its multiples and families obtained from two fields. The following theorem answers their second question for any prescribed family size.

\begin{theorem}\label{t:main}
For every integer $r\ge2$, $\Mfam_r(n)$ holds for every sufficiently large $n$. In particular, it suffices to have
\[
                        n\ge 2^{20}(2r)^{100}.
\]
For some absolute $c>0$ and all sufficiently large $n$,
\[
                        \Qmax(n)\ge c\,n^{5/114}.
\]
\end{theorem}

\begin{theorem}\label{t:pairs}
The property $\Mfam_2(n)$ holds for $n=27,32$ and for every $n\ge1239$. It fails for every $2\le n\le9$ by a computer-assisted exclusion. Consequently the least order of a pair lies in $[10,27]$.
\end{theorem}

The existence threshold and the least individual order are different parameters. Neither endpoint $1239$ nor $27$ is asserted to be best possible. In particular, the unrestricted problem at order 10 is open in this work. Appendix~\ref{sec:cycle-min} shows that 27 is optimal if one square uses all rays of the three-factor formula~\eqref{eq:cycle}, even when its partner is allowed to repeat rays.

Our upper bounds use the dimensions of the spans of the one-dimensional projections defined by the cells. In particular, the proportion of the classical upper bound $n-1$ attainable by a family of maximal squares tends to zero.

\begin{theorem}\label{t:upper-rank}
For all $n\ge2$ we have $3\Qmax(n)\le n$. As $n\to\infty$,
\[
                 \Qmax(n)\le\frac{n}{\log n}
                 \big(\log\log n-\log\log\log n+O(1)\big).
\]
\end{theorem}

Before the proof in Section~\ref{sec:rank-bound}, we give a short elementary estimate. It uses two ways of expanding a given cell, once along a row and once along a column. This estimate suffices to exclude a pair through order six and also admits a formal proof.

\begin{proposition}\label{p:upper}
For $n\ge2$ every family counted by $\Qmax(n)$ satisfies
\[
                          5r<2(n-1).
\]
In particular a maximal pair requires $n\ge7$.
\end{proposition}
\begin{proof}
Fix a cell and consider a single maximal square. Write $x$ for its entry and remove its row and column. On the remaining $m$ by $m$ grid, $m=n-1$, put
\[
               w_{ij}=|\ip{v_{ij}}{x}|^2 .
\]
Each row and column sum is one by Parseval, since the omitted entries are orthogonal to $x$. Let $d_i,e_j$ denote the numbers of positive weights on row $i$ and column $j$. Each is at least two, as a one-term expansion would repeat a ray.

If $w_{ij}>0$, then $d_i$ and $e_j$ cannot both equal two. Indeed, subtract $\ip{v_{ij}}{x}v_{ij}$ from $x$. The residual is nonzero and the two expansions would make it proportional both to another entry of row $i$ and to another entry of column $j$. Those entries occupy different cells. Thus $d_i+e_j\ge5$ on the support. Writing $K$ for its size, we obtain
\[
         2K=\sum_{i,j}w_{ij}(d_i+e_j)\ge5m .
\]
Equality would give degrees 2 and 3, in either order, at the ends of every support edge. At every vertex the sum of the degrees of its neighbors would then be six. Summing this last identity over the $2m$ vertices counts $d_i+e_j=5$ once per edge. Hence $5K=12m$, incompatible with $2K=5m$ for $m>0$.

For different squares the supports on this same grid are pairwise disjoint by product orthogonality. They have total size at most $m^2$. Summing the strict inequality $2K>5m$ over a nonempty family gives $5rm<2m^2$ as required. The empty family also satisfies the bound.
\end{proof}

\subsection*{Strategy and related work}

There are two obstacles to passing from isolated examples to all large orders. First, repeating an entry in two different blocks can destroy maximal cardinality even when every line and every product basis is correct. Second, products of known orders have restrictive factorizations. We deal with the first obstacle by moving the vectors within designated subspaces and with the second by keeping a common blank subsquare through successive constructions. The size of this hole can absorb a prescribed remainder.

The construction in Section~\ref{sec:cycle} uses only classical squares in three factors. The symbol used in each Fourier coordinate depends on whether the next coordinate is zero. This cyclic dependence allows the ray to identify a whole cell. It also forces one of two inner products to vanish. The character constructions of~\cite{LZC} and the families with classical companions of Ball and Simoens~\cite{BSlarge} provide related examples. At order 27 we choose the rows and columns on the full product, where they need not consume any of the four local symbol directions.

Section~\ref{sec:holes} develops a quantum version of the weighted construction of Brouwer and van Rees~\cite{BvR}. Han et al.~\cite{Han} use related constructions for nonclassical quantum squares. Zhang and Cao~\cite[Construction 4.6]{ZC} give a singular direct product for a maximal square with a classical companion. Here all specified quantum outputs must have distinct rays. We keep track of the entire missing tensor subspace to allow another maximal family to fill it. Section~\ref{sec:all} uses first the Chinese remainder theorem and then a sieve to prove Theorem~\ref{t:main}.

On prime-power cubes, Proposition~\ref{p:cube} uses this freedom to give $\lfloor(q+1)/2\rfloor$ outputs at order $q^3$ for every prime power $q\ge3$ except $5$. The count is best possible within its specified model.

Sections~\ref{sec:small}--\ref{sec:cut} prove the existence assertions of Theorem~\ref{t:pairs}. For the exclusions we study the zero patterns of transitions between bases, extending the support approach used by Ball and Simoens at order six~\cite{BS}. The finite calculations retain necessary conditions only. At order nine even those conditions are too weak by themselves. Incidence constraints on repeated subspaces eliminate the remaining patterns.

Later work on the construction of~\cite{LZC} concerns its input groups. Donahue~\cite{Donahue} gives obstructions and examples for abelian and nonabelian groups, and He~\cite{He} shows that 27 is the least order of a nonabelian group satisfying Donahue's conditions. These results concern the order of the input group and do not address the existence of pairs in every large order.

\section{Methodology}\label{sec:methods}

\paragraph{Derivation and scope.}
The proof of Theorem~\ref{t:main} consists of general constructions and number theory. No finite search is needed. The bound $5639$ for pairs uses classical design results and the explicit constructions below. The smaller sufficient bound $1239$ uses a finite list of deductions and a separate argument for the infinite tail. For the exclusions through order nine, the search enumerates supports of possible unitary matrices, with exact integer operations. It makes no discretization of complex amplitudes. An inconclusive branch is retained. The final contradictions use orthogonality and dimension over $\CC$. The restriction at orders 10 and 11 in Appendix~\ref{app:regular} depends on an additional symmetry assumption.

\paragraph{Formal verification.}
The Lean 4 project uses Mathlib. The theorems \texttt{eventual\_hilbert} and \texttt{effective\_hilbert} in the namespace \texttt{QuantumLatin} prove eventual existence and the explicit polynomial threshold of Theorem~\ref{t:main}. They use orthonormal bases on lines and in the complex tensor product, and injectivity up to complex scalar multiplication. Both constructions use only weights zero and one. For the $5/114$ exponent the formal argument assumes the residue avoidance statement proved in Lemma~\ref{l:sieve}. Lean also verifies the pairs of orders 27 and 32, both sufficient thresholds for pairs, Proposition~\ref{p:upper}, inequality~\eqref{eq:upper-finite} and both assertions of Theorem~\ref{t:upper-rank}. In particular \texttt{pairs\_hilbert} proves existence for every $n\ge1239$, including the classical inputs and the continuation to all larger orders. The exclusions through order nine use separate arguments.

\paragraph{Computational checks.}
A JavaScript verifier checks each deduction in the positive certificate. A separate Python verifier checks the deductions and constructs the finite classical inputs. A third program derives the coverage without reading the certificate. C++ and Python programs implement the exclusions. Alternative enumerations check the small cases and the list of initial comparisons at order nine. For each discarded comparison a second search checks all indicated deletions and the resulting failure of Hall's condition. A separate partition test checks the final classification. Appendix~\ref{app:repro} describes what the programs share and how to reproduce the computations.

\paragraph{Use of AI.}
The proofs, computations, formalization and draft were developed using AI under the direction of Sergio Hernandez Lopez. External peer review is pending.

\paragraph{Licence.}
\textcopyright\ 2026 Sergio Hernandez Lopez. Manuscript licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\paragraph{Data availability.}
\archiveStatement

\section{A construction on three factors}\label{sec:cycle}

Recall that $r$ mutually orthogonal classical squares of order $k$ give $k^2$ words
\[
                 (R,C,L_1,\ldots,L_r),
\]
with each letter in a $k$-element alphabet. The first two coordinates name the cell. Any two coordinates specify one word uniquely. Conversely this property gives the squares. For a finite field of order $q$, the symbols $R+cC$ with $c$ running through the nonzero field elements prove $\Cfam_{q-1}(q)$. Taking coordinates componentwise shows that $\Cfam_s(a)$ and $\Cfam_s(b)$ imply $\Cfam_s(ab)$.

\begin{proposition}\label{p:cycle}
If $\Cfam_{2r}(n_j)$ holds for $j=0,1,2$ with $n_j\ge2$, then $\Mfam_r(n_0n_1n_2)$ holds. In particular $\Mfam_r(q^3)$ holds for every prime power $q\ge2r+1$.
\end{proposition}
\begin{proof}
Set $N=n_0n_1n_2$ and read $j$ cyclically modulo three. Label the $2r$ classical squares in factor $j$ by $(i,b)$ with $1\le i\le r$ and $b\in\{0,1\}$. Write $L_{j,i,b}$ for their symbols at a local cell, using integers $0,\ldots,n_j-1$. A global row or column is a tuple of three local rows or columns, so a cell specifies one local cell in every factor. Write $\ph(z)=\exp(2\pi\ii z)$.

For square $i$ use the vector whose coordinates are
\begin{equation}\label{eq:cycle}
 \frac1{\sqrt N}\,
 \ph\left(\sum_{j=0}^{2}\frac{t_j L_{j,i,[t_{j+1}\ne0]}}{n_j}\right),
 \qquad 0\le t_j<n_j.
\end{equation}
Brackets denote an indicator. Every coordinate has modulus $N^{-1/2}$, so these are unit vectors. Write $v$ for one such vector and $e_j$ for the triple with a single one at $j$. Two phase-invariant ratios give
\[
  \frac{v(e_j)}{v(0)}=\ph(L_{j,i,0}/n_j),\qquad
  \frac{v(e_j+e_{j+1})}{v(e_{j+1})}=\ph(L_{j,i,1}/n_j).
\] These two symbols determine the local cell by classical orthogonality. Hence the ray determines all three cells.

For two cells and a fixed $i$, let $\delta_{j,b}$ indicate agreement in symbol $L_{j,i,b}$. Form the matrices
\[
 T_j=\begin{pmatrix}1&1\\ n_j\delta_{j,0}-1& n_j\delta_{j,1}-1\end{pmatrix}.
\]
Their row index is $[t_j\ne0]$ and their column index is $[t_{j+1}\ne0]$. Summing the phase difference over the allowed $t_j$ gives exactly the displayed entry. Summation over the eight patterns of zero and nonzero coordinates therefore gives $N$ times the inner product as $\tr(T_0T_1T_2)$.

An unchanged local cell gives $E_j$ and a change of both symbols gives $D$, where
\[
 E_j=\begin{pmatrix}1&1\\ n_j-1&n_j-1\end{pmatrix},
 \qquad D=\begin{pmatrix}1&1\\-1&-1\end{pmatrix},
 \qquad E_jD=D^2=0.
\]
In a common row or column each changed cell gives $D$ in every square. The trace is then zero for distinct cells, using cyclic invariance and the factor $E_jD$ or $D^2$. To check a pair of squares, at each changed cell at most one of their four classical symbols can agree. Thus at least one of the two matrices there is $D$. If only some cells change, choose a change immediately after an unchanged cell. The factor $E_jD$ kills one trace. If all three change, some square has $D$ at least twice. Two of three cyclic positions are adjacent, giving $D^2$. This proves product orthogonality.
\end{proof}

\section{Maximal arrays with a hole}\label{sec:holes}

\begin{definition}\label{def:hole}
For $m\ge2$ and $d\ge0$, let $\Ifam_r(m,d)$ denote the following structure. There are $r$ arrays of side $m+d$ sharing a blank $d$ by $d$ subsquare in their last rows and columns. In array $i$ the output space is $U_i\oplus V_i$ with dimensions $m,d$. Each filled cell contains a unit vector. We require the following properties.
\begin{enumerate}
\item Every ordinary row and column (one of the first $m$) is an orthonormal basis of $U_i\oplus V_i$. The filled part of each of the last $d$ rows and columns is an orthonormal basis of $U_i$.
\item In arrays $i\ne j$ the cellwise products form an orthonormal basis of
\[
  (U_i\otimes U_j)\oplus (U_i\otimes V_j)\oplus (V_i\otimes U_j).
\]
\item Within each array the rays in filled cells are all distinct. If $d=1$, no filled entry lies entirely in $V_i$.
\end{enumerate}
Here $m$ counts the ordinary rows and $d$ is the hole size. In particular $\Ifam_r(m,0)=\Mfam_r(m)$.
\end{definition}

For $r\ge2$ an immediate necessary condition is $m\ge2d$. The $2md$ cells with exactly one index in the last $d$ positions give orthonormal tensors in $U_i\otimes U_j$, of dimension $m^2$.

The last restriction in Definition~\ref{def:hole} allows us to move each ray within a part of dimension at least two. The following finite choice argument also works with more than two summands.

\begin{lemma}[Separating rays]\label{l:separate}
Let $W$ be a finite orthogonal direct sum of finite-dimensional complex spaces with fixed orthonormal coordinates. Given a finite list of nonzero vectors, suppose each has nonzero projection to some summand of dimension at least two. For any finite set of forbidden rays in an ambient space containing $W$, there is a direct sum of unitaries on the summands carrying every listed vector away from all forbidden rays. The matrices may be chosen with algebraic entries. Distinct rays within the list stay distinct by invertibility.
\end{lemma}
\begin{proof}
In each summand of dimension $s\ge2$ apply
\[
 F_s\operatorname{diag}(1,z,\ldots,z^{s-1}),
 \qquad (F_s)_{ab}=s^{-1/2}\ph(ab/s),\quad 0\le a,b<s.
\]
For a nonzero projected vector every resulting coordinate is a nonzero polynomial in $z$ of degree at most $s-1$. There are finitely many roots to avoid, so a root of unity can be chosen making all such coordinates nonzero. Choose one suitable summand for each vector. Now apply $\operatorname{diag}(1,w,1,\ldots,1)$ in every summand of dimension at least two, with the same $w$. In its chosen summand the ratio of the second to the first coordinate of each vector is a nonzero constant times $w$. Each possible collision thus excludes at most one $w$. Choose a root of unity outside this finite set. Both choices can use a grid of roots larger than the corresponding sum of degree bounds or count of forbidden pairs.
\end{proof}

All subsequent applications act on an entire local array in one output at a time. This preserves its inner products, distinctness within that array and all indicated subspaces, including tensor subspaces. When inserting multiple local arrays we apply Lemma~\ref{l:separate} successively with the rays already placed in that output as forbidden rays. Only the summands used by the new local array need to be moved.

\begin{lemma}[Deleting and filling]\label{l:delete}
For $m\ge2$, $\Mfam_r(m+1)$ implies $\Ifam_r(m,1)$. If $\Ifam_r(m,d)$ and $\Mfam_r(d)$ hold with $d\ge1$, then $\Mfam_r(m+d)$ holds.
\end{lemma}
\begin{proof}
Delete the bottom right cell after using one unitary in each output to make its vector span $V_i$. The last row and column lose just that direction. Each product basis loses exactly the direction $V_i\otimes V_j$. By maximality no surviving ray lies in the deleted one-dimensional summand.

Conversely, put the filler in the $V_i$ spaces. It supplies exactly the missing parts of the rows, columns and product bases. Fix the filler and apply Lemma~\ref{l:separate} to the original arrays. The one-dimensional restriction in the definition handles $d=1$.
\end{proof}

\subsection{The weighted construction}

\begin{theorem}\label{t:weight}
Suppose $\Cfam_{r+1}(k)$ holds. Choose $k$ nonnegative integers $d_1,\ldots,d_k$ for which $\Ifam_r(m,d_a)$ holds for every $a$. Then
\[
                          \Ifam_r(mk,h),\qquad h=\sum_{a=1}^k d_a,
\]
holds. In particular, zero weights require $\Mfam_r(m)$ only when they are used.
\end{theorem}
\begin{proof}
Let the classical master words be
\[
                       (R,C,L_1,\ldots,L_r,H).
\]
In each of the first $r+2$ coordinates replace each symbol by $m$ ordinary positions. To each $H$-value $a$ assign a separate set of $d_a$ extra positions, shared as labels across all the first $r+2$ coordinates. For the output spaces, positions index orthonormal coordinate vectors. Thus different groups of positions represent orthogonal summands.

For each word with $H=a$, insert a copy of $\Ifam_r(m,d_a)$ on its ordinary and extra groups. The local ordinary rows and columns have labels $R,C$ and the ordinary part of output $i$ has label $L_i$. Local extra rows, columns and summands use the group for $a$. No extra-by-extra address is filled.

Every ordinary-by-ordinary address appears exactly once by the pair $(R,C)$. The pairs $(R,H)$ and $(H,C)$ give the two kinds of mixed addresses. In a fixed ordinary row, the labels $L_i$ occur once each, as do the labels $H$. Thus complete local row bases give a full basis. In a fixed extra row only words with its value of $H$ occur. Their local partial rows are bases of the ordinary summands, once each by $(H,L_i)$. Using $C$ in place of $R$ proves the column assertions.

For outputs $i,j$, each local product basis covers three summands indexed by
\[
               (L_i,L_j),\qquad (L_i,H),\qquad(H,L_j),
\]
with a zero-dimensional summand allowed. Each ordered pair of labels occurs exactly once in its category. Across the words these summands are mutually orthogonal, and their orthogonal direct sum is exactly $(V_i\otimes V_j)^\perp$ for the assembled extra spaces. A product vector can have components in more than one of its three summands. What matters here is the span of each entire local product basis.

Apply Lemma~\ref{l:separate} to the local ordinary and extra parts before each insertion. If $h=1$, exactly one group has positive size. Every surviving ray in a local array using that group has a nonzero ordinary part by the definition of $\Ifam_r(m,1)$. Thus the one-dimensional condition survives assembly.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=6.9mm,y=-6.9mm,font=\small]
\foreach \shift/\rr/\cc/\titletext/\horiz/\verti in
  {0/1/2/{Grid addresses}/C/R,10/3/0/{Product subspaces}/L_2/L_1}{
  \begin{scope}[xshift=\shift*6.9mm]
  \node[font=\small\bfseries,ink] at (3.25,-1.85) {\titletext};
  \node[font=\footnotesize] at (2.5,-1.16) {$\horiz$};
  \node[font=\footnotesize] at (-1.20,2.50) {$\verti$};
  \fill[ink!3] (0,0) rectangle (5,5);
  \fill[accent!7] (0,5) rectangle (5,6.6);
  \fill[accent!7] (5,0) rectangle (6.6,5);
  \fill[black!10] (5,5) rectangle (6.6,6.6);
  \fill[ink] (\cc,\rr) rectangle ++(1,1);
  \fill[accent] (5.8,\rr) rectangle ++(.8,1);
  \fill[accent] (\cc,5.8) rectangle ++(1,.8);
  \foreach \k in {0,...,4}{
    \draw[ink!35,thin] (0,\k)--(6.6,\k) (\k,0)--(\k,6.6);
    \node[font=\footnotesize] at (\k+.5,-.46) {$\k$};
    \node[font=\footnotesize] at (-.46,\k+.5) {$\k$};
  }
  \draw[ink!35,thin] (0,5.8)--(5,5.8) (5.8,0)--(5.8,5);
  \draw[ink] (0,0) rectangle (6.6,6.6) (5,0)--(5,6.6) (0,5)--(6.6,5);
  \foreach \k/\v in {0/5.4,1/6.2}{
    \node[font=\footnotesize,accent] at (-.46,\v) {$E_{\k}$};
    \node[font=\footnotesize,accent] at (\v,-.46) {$E_{\k}$};
  }
  \node[font=\footnotesize,ink] at (5.8,5.8) {hole};
  \end{scope}
}
\end{tikzpicture}
\caption{One word of a master of order five, with two extra groups $E_0,E_1$ of positive sizes. The three dark blocks on the left hold a local array. Its products form a basis of the direct sum of the three dark blocks on the right. Individual products need not lie in a single block. Group widths are schematic.}\label{fig:weights}
\end{figure}

For example, let $L_1=R+C$, $L_2=R+2C$ and $H=C-R$ modulo five and index groups from zero. Give positive weights only to $H=0,1$. In Figure~\ref{fig:weights} the word with $(R,C)=(1,2)$ has $(L_1,L_2,H)=(3,0,1)$. In each diagram the extra labels name the groups for those two values of $H$. One can take $m=224$, $d_0=32$, $d_1=64$ and then fill the hole of size 96, obtaining order $1216$. Section~\ref{sec:cut} supplies the weights and $96=32\cdot3$ is covered by scaling.

\begin{corollary}\label{c:adj}
Suppose $\Mfam_r(m)$ and $\Mfam_r(m+1)$ hold, $m\ge2$. If $\Cfam_{r+1}(k)$, $0\le h\le k$ and either $h=0$ or $\Mfam_r(h)$, then $\Mfam_r(mk+h)$ holds.
\end{corollary}
\begin{proof}
Use $h$ ones and $k-h$ zeros in Theorem~\ref{t:weight}, then apply Lemma~\ref{l:delete} if the hole is nonempty.
\end{proof}

\begin{lemma}[Scaling]\label{l:scale}
For $k\ge1$, if $\Ifam_r(m,d)$ and $\Cfam_r(k)$ hold, then $\Ifam_r(km,kd)$ holds. In particular $\Mfam_r(m)$ and $\Cfam_r(k)$ imply $\Mfam_r(km)$ for $m\ge2$.
\end{lemma}
\begin{proof}
Use master words $(R,C,L_1,\ldots,L_r)$. Give each symbol in every coordinate its own ordinary group of size $m$ and extra group of size $d$. Insert the local arrays using the two groups of each indicated symbol. For any two different coordinates the symbol pair occurs once. The local covering on these groups supplies all ordinary-ordinary and both mixed parts and omits the extra-extra part. This gives address coverage, the bases on lines and the required product bases. Apply Lemma~\ref{l:separate}. If $kd=1$ the input condition is unchanged.
\end{proof}

\section{All sufficiently large orders}\label{sec:all}

\subsection{An elementary proof}

\begin{proof}[Proof of the qualitative part of Theorem~\ref{t:main}]
Fix $r$. If each primary factor $\ell^{v_\ell(t)}$ of an integer $t>1$ is at least $r+2$, then $\Cfam_{r+1}(t)$ follows from finite fields and direct products. Choose distinct primes $p,q>2r+1$ and set $A=p^3$, $B=q^3$. Proposition~\ref{p:cycle} gives $\Mfam_r(A)$ and $\Mfam_r(B)$. For every prime $\ell\le r+1$ let $e_\ell$ be the least exponent with $\ell^{e_\ell}\ge r+2$, and set $D=\prod_{\ell\le r+1}\ell^{e_\ell}$, with the product over primes.

Choose the least nonnegative $m$ such that
\[
                   m\equiv0\pmod A,\qquad m\equiv-1\pmod{BD}.
\]
The Chinese remainder theorem applies since $\gcd(A,BD)=1$. The multiplier $m/A$ is coprime to $D$ and $(m+1)/B$ is a multiple of $D$. We have $A\le m<ABD$, and a multiplier equal to one is allowed. The primary-factor test and Lemma~\ref{l:scale} give $\Mfam_r(m)$ and $\Mfam_r(m+1)$.

For an arbitrary target $n$, take the unique $0\le y<mD$ satisfying
\[
 By\equiv n\pmod m,\qquad
 y\equiv
 \begin{cases}
 1 &\text{if }\ell\mid n,\\
 0 &\text{if }\ell\nmid n
 \end{cases}
 \pmod{\ell^{e_\ell}}\qquad(\ell\mid D).
\]
Here $\gcd(m,BD)=1$. Put $h=By$ and $k=(n-h)/m$. For positive $y$, each prime $\ell\mid D$ dividing $y$ has $\ell^{e_\ell}\mid y$. Thus $y$ passes the primary-factor test, with $y=1$ requiring no multiplication. Thus $h=0$ or $\Mfam_r(h)$ holds. For every prime $\ell\mid D$ the two cases make $n-By$ nonzero modulo $\ell$. Hence $k$ is coprime to $D$. For $n\ge(m+1)BmD$, we have $h<BmD$ and $k\ge BmD>h$, so $\Cfam_{r+1}(k)$ holds. Corollary~\ref{c:adj} finishes the proof.
\end{proof}

\begin{remark}\label{r:log}
This elementary proof already gives a uniform logarithmic lower bound. Choose $p,q\le4(2r+1)$ by Bertrand's postulate. Since each factor of $D$ is at most $(r+2)^2$, the elementary Chebyshev bound $\pi(x)=O(x/\log x)$ gives $\log D=O(r)$. Hence the sufficient threshold $(m+1)BmD\le A^2B^3D^3$ is at most $\exp(Cr)$ for an absolute $C$. Taking $r=\lfloor C^{-1}\log n\rfloor$ gives $\Qmax(n)\gg\log n$.
\end{remark}

\subsection{Two applications of residue avoidance}

The exponential cost in the first proof comes from prescribing a single residue modulo each prime power in $D$. We now leave all but two classes available at each small odd prime.

Write $\mathrm{Av}(z,L)$ if, for every choice of at most two forbidden residues at each odd prime up to $z$, there exists an integer in $[0,L)$ avoiding all forbidden residues. Translation then gives the same conclusion on any interval of $L$ consecutive integers.

\begin{lemma}\label{l:effective}
Let $r\ge2$, $z\ge2r$ and $L\ge1$ be integers. If $\mathrm{Av}(z,L)$, then
\[
                 \Mfam_r(n)\qquad(n\ge 2^{20}z^{10} L^3).
\]
\end{lemma}
\begin{proof}
Call an integer \emph{rough} if it has no prime divisor at most $z$. A rough integer greater than one satisfies $\Cfam_{2r}$ by the primary-factor test. Let $P$ be the least power of two greater than $z$, and choose primes $z<p<2z<q<4z$ by Bertrand's postulate. Put $A=p^2$ and $B=Pq$. By the Chinese remainder theorem choose $0\le w<2AB$ such that
\[
           w\equiv0\pmod A,\qquad w\equiv B-1\pmod{2B}.
\]
Thus $w=At_0$ and $w+1=Bv_0$ with $t_0,v_0$ both odd. Set
\[
 t=t_0+2Bs,\qquad v=v_0+2As,\qquad m=At.
\]
At each odd prime up to $z$ both slopes are invertible. We may choose $L\le s<2L$ so that $t$ and $v$ are rough. Each is greater than one. Now
\[
                 m=p\cdot p\cdot t,\qquad m+1=P\cdot q\cdot v
\]
both satisfy $\Mfam_r$ by Proposition~\ref{p:cycle}. Since $t<4BL$, we have $m+1\le 4ABL\le128z^4 L$.

Let $D'=q^2$ for even $n$ and $D'=Pq$ for odd $n$. In either case $\gcd(D',m)=1$. Choose $0\le y_0<2m$ odd with $D'y_0\equiv n\pmod m$, using the oddness of $m$. Put $y=y_0+2ms'$. Since $m$ is rough, at most two classes of $s'$ at each small odd prime make either $y$ or $n-D'y$ zero modulo that prime. Apply $\mathrm{Av}(z,L)$ again to choose $L\le s'<2L$ avoiding all these classes. With $h=D'y$ we have
\[
 h\le64z^2mL,\qquad (m+1)h\le 128^2\cdot64 z^{10}L^3\le n.
\]
It follows that $k=(n-h)/m$ is an integer at least $h>1$. It is odd by the choice of $D'$, and rough by the exclusions. Thus $\Cfam_{r+1}(k)$ holds. Also $y$ is rough and greater than one, so Proposition~\ref{p:cycle} gives $\Mfam_r(h)$. Corollary~\ref{c:adj} applies, including the case $h=k$.
\end{proof}

\subsection{An explicit polynomial bound}\label{s:brun}

The next argument gives absolute constants for every family size and can be verified in its entirety in Lean. We first give a version of Brun's elementary sieve with the constants needed here.

\begin{lemma}\label{l:brun}
For every integer $z\ge2$ we have $\mathrm{Av}(z,z^{30})$.
\end{lemma}
\begin{proof}
For each odd prime $p\le z$ let $R_p$ be its set of forbidden residues and put $w_p=|R_p|/p$. For a set $S$ of these primes write
\[
 V(S)=\prod_{p\in S}(1-w_p),\qquad C_b(S)=\prod_{p\in S}(1+b w_p).
\]
In $[0,X)$ take the integers congruent to $a$ modulo $d$, where $X,d$ are positive integers and $d$ is coprime to every prime under consideration. Write $Y=X/d$. Let $N(S)$ count those integers avoiding the forbidden classes for every $p\in S$. The error is $E(S)=N(S)-YV(S)$. Call $S$ accurate to $\delta$ above $M$ if
\[
                  |E(S)|\le \delta Y V(S)
                  \quad\text{whenever }Y\ge M
\]
for all such progressions.

\paragraph{Adding a block.}
Suppose $A$ is accurate to $\delta\ge0$ above $M$, and $S$ is disjoint from $A$. For any nonnegative integer $k$,
\begin{equation}\label{eq:truncate}
 |E(A\cup S)|\le YV(A)\big(\delta C_1(S)+4^{-k}C_4(S)\big)
                   \qquad(Y\ge M z^k).
\end{equation}
For $k=0$ use $0\le N(A\cup S)\le N(A)$ and $V(S)\le1$. For $S=\varnothing$ the claim follows directly. Otherwise choose $p\in S$ and put $T=S\setminus\{p\}$. From $N(A\cup T)$ subtract the counts on $|R_p|$ progressions of modulus $dp$, one per forbidden class. The main terms obey the same subtraction, since the new length parameter is $Y/p$. Induct on $|S|$, using depth $k$ in the first term and $k-1$ on the subtracted terms. The latter have $Y/p\ge Mz^{k-1}$. On adding absolute errors the multipliers of $C_1(T)$ and $C_4(T)$ are respectively $1+w_p$ and $1+4w_p$, as required.

\paragraph{The cost of a block.}
For $S\subseteq(\sqrt z,z]$ we claim
\begin{equation}\label{eq:cost}
                 C_1(S)\le405 V(S),\qquad C_4(S)\le620000 V(S).
\end{equation}
If $z\le8$, then $S\subseteq\{3,5,7\}$. Each factor in the two ratios is at most 5 and 11 respectively, which suffices. Otherwise every $p\in S$ is at least 5. The positive multiples up to $z$ of different primes in $S$ are disjoint, so $\sum_{p\in S}\lfloor z/p\rfloor\le z$. Also $\lfloor p/3\rfloor$ is distinct for these primes, since in each triple $3j,3j+1,3j+2$ at most one entry is a prime above three. These positive quotients are at most $\lfloor z/3\rfloor$. Consequently
\[
                      \sum_{p\in S}1/p\le 4/3.
\]
For $0\le x\le 1/5$ one has
\[
            \frac{1+2x}{1-2x}\le e^{9x/2},\qquad
            \frac{1+8x}{1-2x}\le e^{10x}.
\]
Indeed, replacing the exponentials by their Taylor polynomials of degrees three and two and clearing denominators gives the nonnegative differences
\[
 x\left(\tfrac12-\tfrac{243}8 x^3\right)+
 x^2\left(\tfrac98-\tfrac{81}{16}x\right),\qquad
 x^2(30-100x).
\]
Using $w_p\le2/p$ now bounds the ratios by $e^6<405$ and $e^{40/3}<620000$, proving~\eqref{eq:cost}.

\paragraph{Iteration.}
We show by strong induction on $z\ge2$ that every set of odd primes up to $z$ is accurate to
\[
        \delta_t=\frac{99}{100}\,2^{-10t}
             \quad\text{above}\quad z^{10t+30}
                      \qquad(t=0,1,\ldots).
\]
For $z=2,3$ at most one prime is present. The error is at most three by counting the original progression and at most two subprogressions. Here $V\ge1/3$ and $Y\ge10\cdot2^{10t}$, as needed.

For $z\ge4$ split the primes into $A$ up to $\lfloor\sqrt z\rfloor$ and the remaining block $S$. Use the induction hypothesis for $A$ with $t+1$ and~\eqref{eq:truncate} with $k=5t+10$. The length suffices since
\[
 z^{5t+10}\lfloor\sqrt z\rfloor^{10(t+1)+30}\le z^{10t+30}.
\]
By~\eqref{eq:cost} the error divided by $YV(A\cup S)$ is at most
\[
              405\delta_{t+1}+620000\,4^{-(5t+10)}\le\delta_t .
\]
This completes the induction. Take all odd primes up to $z$, with $d=1$, $X=z^{30}$ and $t=0$. Since $\delta_0<1$ and the main term is positive, an integer survives.
\end{proof}

\begin{proof}[Proof of the explicit bound in Theorem~\ref{t:main}]
Use Lemmas~\ref{l:effective} and~\ref{l:brun} with $z=2r$ and $L=z^{30}$. In particular, if $n\ge2^{220}$ and $x=(n/2^{20})^{1/100}$, then $r=\lfloor x/2\rfloor$ is at least two and $\Qmax(n)\ge r\ge x/4$.
\end{proof}

\subsection{An improved asymptotic exponent}

For the asymptotic result we use the following sharper form of residue avoidance.
\begin{lemma}\label{l:sieve}
Set $\alpha=64/15$. For sufficiently large integers $z$, prescribe at most two forbidden residue classes for each odd prime $\ell\le z$. Every interval of $\lceil z^\alpha\rceil$ consecutive integers contains an integer avoiding all these classes. The threshold is uniform in the interval and the residue choices.
\end{lemma}
\begin{proof}
Enlarge the forbidden sets to two distinct classes at each odd prime. Put $Z=z+1$, $P_Z=\prod_{2<\ell<Z}\ell$ over primes, and $X=\lceil z^\alpha\rceil$. Encode each interval member by the product of those primes for which it belongs to a forbidden class, keeping multiplicities of identical products. For $d\mid P_Z$ the number of these products divisible by $d$ is
\[
           Xg(d)+r_d,\qquad
           g(d)=\frac{2^{\omega(d)}}d,\qquad
           |r_d|\le 2^{\omega(d)},
\]
where $\omega$ counts distinct prime factors. Indeed the Chinese remainder theorem gives $2^{\omega(d)}$ classes modulo $d$, each with a counting error of at most one.

We apply the dimension-two lower-bound sieve of Diamond, Halberstam and Richert~\cite[Theorem 9.1]{DH}, in the form recorded in~\cite[(20)]{FK}. Here the sieve input is a finite multiset with squarefree-divisor counts $Xg(d)+r_d$. The multiplicative density satisfies $0\le g(\ell)<1$ at every prime, with $g(2)=0$ and $g(\ell)=2/\ell$ for odd primes. The dimension condition follows from Mertens' estimate, uniformly for $2\le w<W\le Z$,
\[
 \prod_{w\le\ell<W}(1-g(\ell))^{-1}
 \le \left(\frac{\log W}{\log w}\right)^2
                  \left(1+O(1/\log w)\right).
\]
For odd $\ell$ the ratio of the individual factor to $(1-1/\ell)^{-2}$ equals $1+1/(\ell(\ell-2))$. This also gives $V=\prod_{\ell\mid P_Z}(1-g(\ell))\asymp(\log Z)^{-2}$, with absolute constants.

Take $u=4.2666$ and $Y=Z^u$, so $2\le Z\le Y$ and $\log Y/\log Z=u$. The interval calculation of Booker and Browning~\cite[ancillary table, row 2]{BB} gives the sifting limit $\beta_2<4.266451$, so the lower sieve function satisfies $f_2(u)>0$. The number of products coprime to $P_Z$ is at least
\[
 XV\left(f_2(u)-O\left(\frac{(\log\log Y)^2}{(\log Y)^{1/6}}\right)\right)
       -2\sum_{\substack{d\mid P_Z\\ d<Y}}4^{\omega(d)}|r_d|.
\]
In this form the dimension is fixed, the constant in the dimension condition is absolute, and the implicit sieve constant is uniform for our multisets. For squarefree $d$ the weight $8^{\omega(d)}$ counts ordered factorizations into eight positive integers. Summing over the first seven factors bounds the last term in absolute value by $2Y(1+\log Y)^7$. Relative to $XV$ this is $O(z^{-1/15000}(\log z)^9)$ since $\alpha-u=1/15000$. Thus the lower bound is eventually positive. All estimates are independent of the choices of residues.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{t:main}]
Take $z=2r+1$ and $L=\lceil z^{64/15}\rceil$. For all sufficiently large $r$, Lemmas~\ref{l:sieve} and~\ref{l:effective} give $\Mfam_r(n)$ whenever
\[
 n\ge C z^{114/5},\qquad C=2^{23},
\]
since $L\le2 z^{64/15}$ and $10+3(64/15)=114/5$. For a given large $n$ take
\[
              r=\left\lfloor \tfrac13(n/C)^{5/114}\right\rfloor .
\]
Then $2r+1\le3r$, and eventually $r\ge\tfrac16(n/C)^{5/114}$. This proves the claimed uniform bound.
\end{proof}

\section{An upper bound from subspaces and projections}\label{sec:rank-bound}

The other squares in a family limit how many entries of one square
can lie in a given subspace. We will apply this first to planes and
then to subspaces of growing dimension.

\begin{lemma}\label{l:upper-mass}
Let $x=(x_s)$ be a member of a family of $r\ge1$ pairwise orthogonal
maximal quantum Latin squares of order $n\ge2$, and put $q=n/(r+1)$.
For every $d$-dimensional subspace $W\subseteq\CC^n$, $d\ge1$,
and every $a\in W$,
\begin{equation}\label{eq:upper-mass}
          \sum_{s:\,x_s\in W}|\ip{a}{x_s}|^2\le q^{d-1}\|a\|^2 .
\end{equation}
In particular $W$ contains at most $dq^{d-1}$ entries.
\end{lemma}
\begin{proof}
For any unit vector $f\perp x_s$,
\begin{equation}\label{eq:upper-energy}
               \sum_{t:\,x_t\perp x_s}|\ip{f}{x_t}|^2\ge r+1 .
\end{equation}
Indeed, for each other square $y$, expanding $f\otimes y_s$ in
the product basis gives
\[
                  1=\sum_t |\ip{f}{x_t}|^2|\ip{y_s}{y_t}|^2 .
\]
At $t=s$ the first factor is zero, and elsewhere on the row or column of $s$ the second is zero. At a contributing cell the second factor is positive, so orthogonality of the product vectors at $s,t$ gives $x_t\perp x_s$. The same product orthogonality applied to two other squares $y,y'$ makes their contributing sets disjoint.
Dropping the second factors therefore gives at least $r-1$, and the
row and column of $s$ each supply one more.

We prove~\eqref{eq:upper-mass} by induction. The case $d=1$ is maximality.
For $d\ge2$ and $x_s\in W$, sum
\eqref{eq:upper-energy} over an orthonormal basis of $W\cap x_s^\perp$.
Multiply by $|\ip{a}{x_s}|^2$ and sum over these $s$. For
$u_t=P_Wx_t\ne0$, put $H_t=W\cap u_t^\perp$, where $P_W$ denotes
orthogonal projection. When $x_s\in W$ we have $\ip{x_s}{u_t}=\ip{x_s}{x_t}$. Thus for $x_t\perp x_s$ the projection of $x_t$ on $W\cap x_s^\perp$ is $u_t$. Also $\|u_t\|^2\|P_{H_t}a\|^2=\|u_t\|^2\|a\|^2-|\ip{a}{x_t}|^2$. Interchanging the sums and applying induction
to $P_{H_t}a$ gives
\begin{align*}
 (d-1)(r+1)\sum_{s:\,x_s\in W}|\ip{a}{x_s}|^2
 &\le\sum_{t:\,u_t\ne0}\|u_t\|^2
                   \sum_{s:\,x_s\in H_t}|\ip{a}{x_s}|^2\\
 &\le q^{d-2}\sum_t
                \big(\|u_t\|^2\|a\|^2-|\ip{a}{x_t}|^2\big)\\
 &=q^{d-2}n(d-1)\|a\|^2
\end{align*}
by the row bases. This proves~\eqref{eq:upper-mass}.
Summing over an orthonormal basis of $W$ gives the cell count.
\end{proof}

\begin{proof}[Proof of the finite bound in Theorem~\ref{t:upper-rank}]
Suppose we have $r\ge1$ pairwise orthogonal maximal squares. Write
$m=n-1$, $p=m/r$ and $q=n/(r+1)$. Fix a grid row $E$. Off $E$, a
cell uses at least two coordinates of $E$ in each square by maximality.
We compare the supports as sets of column indices on $E$, using the basis of the corresponding square in each case. The supports are pairwise disjoint and avoid the cell's own column, so $p\ge2$
and $1<q<p$.

\paragraph{Dimensions of the projector spans.}
For each square $x$ put $P_s=x_sx_s^*$,
$D_x=\dim_{\CC}\Span\{P_s:s\text{ a cell}\}$.
As $B$ varies over traceless complex matrices, the arrays
$(\tr(BP_s))_s$ form a space of dimension $D_x-1$ by nondegeneracy of
the trace pairing and $\sum_sP_s=nI$. Indeed the image of all matrices has dimension $D_x$, and its constant direction comes from scalar matrices. The arrays from traceless matrices have zero row and column sums, so they lie in a space of dimension $m^2$. The spaces for
different squares are mutually orthogonal. Indeed, for another square
with projections $Q_s$, the product basis gives
$\sum_sP_s\otimes Q_s=I$. Hence
\[
             \sum_s\overline{\tr(BP_s)}\,\tr(B'Q_s)
                 =\tr(B^*)\tr(B')=0
\]
for traceless $B,B'$. Thus $\sum_x(D_x-1)\le m^2$, or
\begin{equation}\label{eq:upper-ranks}
                       \sum_x (D_x-n)\le rm(p-1).
\end{equation}

\paragraph{Two coordinates.}
Suppose $3r>m$. Then $q<3$ and every plane contains at most five
cells of one square by Lemma~\ref{l:upper-mass}. In a fixed square $x$
there are at most $D_x-n$ distinct pairs of $E$ coordinates occurring
as exact supports of entries off $E$. Indeed, the $n$ diagonal projectors already occur
on $E$, and one projector for each such pair adds independent
off-diagonal entries. Each pair allows at most three cells off $E$ since its plane already contains both basis rays.
At each cell off $E$ at least $3r-m$ squares use two coordinates by
the support budget. Therefore
\[
               nm(3r-m)\le 3rm(p-1)=3m(m-r).
\]
Since $3(m-r)<2m<2n$, this gives $3r-m<2$ and hence $3r\le n$ by integrality.

\paragraph{Several coordinates.}
Take an integer $k\ge2$ with $k+1>p$, and put
\[
             \alpha=\frac{k+1-p}{k-1},\qquad C=\frac{k(p-1)}{\alpha}.
\]
Call an entry off $E$ small if its support in $E$ has size at most $k$.
At least a fraction $\alpha$ of the $rnm$ entries off $E$ are small,
since the average support size is at most $p$, every size is at least
two and the remaining sizes are at least $k+1$.

In one square $x$, take a basis vector $a$ of $E$. Let $V_a$ be the
span of $a$ and the small entries using its coordinate. Put
\[
             g_a=\dim V_a-1,\qquad
             b_a=\sum_{s:\,x_s\text{ small}}|\ip{a}{x_s}|^2.
\]
We have
\[
                        \sum_{a\in E}g_a\le k(D_x-n).
\]
Indeed, start with the $n$ diagonal projectors from $E$ and add
projectors of small entries until they span all the latter, adding
only linearly independent ones. Applying the selected matrices to $a$
spans $V_a$, since $P_sa$ is a nonzero multiple of $x_s$ precisely
when $x_s$ uses $a$. Each added projector acts nontrivially on at
most $k$ coordinates.

In each square $\sum_{a\in E} b_a$ counts the small entries by Parseval,
and $b_a=0$ exactly when $g_a=0$. Hence we can choose a square and coordinate with
\[
         b_a\ge ng_a/C,\qquad 0<g_a<C ,
\]
since over the family the total $b_a$ is at least $\alpha rnm$, the total $g_a$ by~\eqref{eq:upper-ranks} is
at most $krm(p-1)$, and each $b_a\le m<n$ by summing over the other rows.

Write $g=g_a$. On $V_a$ choose $g$ coordinates besides $a$ so that
restriction to these $g+1$ coordinates is injective. This is possible
by extending the coordinate functional at $a$ to a basis of the dual.
If $g\ge k-1$, each small entry using $a$ lies in one of
$\binom{g}{k-1}$ subspaces of dimension $k$ containing $a$, obtained
by setting all but $k-1$ of the other chosen coordinates to zero.
By~\eqref{eq:upper-mass} each contributes at most $q^{k-1}-1$ to $b_a$,
subtracting the entry $a$ itself. If $g<k-1$ use $b_a\le q^g-1$
and monotonicity of $(q^g-1)/g$, which is $(q-1)$ times the mean of the first $g$ powers of $q$ starting from one. Since
$\binom{g}{k-1}/g=\binom{g-1}{k-2}/(k-1)$ for $g\ge k-1$
and $g<C$ with $C\ge k$ (as $p\ge2$ and $\alpha\le1$), in either case
\begin{equation}\label{eq:upper-finite}
                  n\le\frac{C}{k-1}
                     \binom{\lceil C\rceil-2}{k-2}(q^{k-1}-1).
\end{equation}

For example, if $p\le3$, use $k=3$. Then $C\le12$ and $q<3$ give $n<6\cdot10\cdot8=480$. In particular $3\Qmax(n)<n-1$ for every $n\ge480$.

For use in Section~\ref{s:concentrate} note that $p\to\infty$ as $n\to\infty$ along any sequence of nonempty families. Otherwise take $k=\lceil 2p\rceil$ in~\eqref{eq:upper-finite} along a subsequence on which $p$ is bounded. Then $\alpha\ge1/2$ and the right side is bounded. We prove the asymptotic part next.
\end{proof}

\subsection{Concentration of supports}\label{s:concentrate}

The binomial coefficient in~\eqref{eq:upper-finite} allows the supports to range over a set of order $p^2$ even when $k$ is close to $p$. We will reduce the number of available coordinates by removing groups of cells, controlling the loss by the dimension of a space of projected matrices.

\begin{proof}[Proof of the asymptotic part of Theorem~\ref{t:upper-rank}]
Keep $p=(n-1)/r$. We prove
\begin{equation}\label{eq:plogp}
                      \log n\le p\log p+O(p).
\end{equation}
We may assume $\log n\ge p\log p$ and $p$ large. Choose uniformly a square $x$ from the family, an ordered pair $E,F$ of distinct rows, and a cell $s$ on $F$. Call this a test. Write $S_s\subseteq E$ for the support of $x_s$ in the basis on $E$ and $K=|S_s|$. As before, $2\le K$ and $\mathbb E K\le p$.

\paragraph{The reverse change of basis.}
Call $a\in S_s$ heavy if the basis vector $a$ uses more than $2p$ entries of $F$. Call a test good if it has at most $4p/5$ heavy coordinates. Write $\Delta=\mathbb E(p-K)_+$, so that $\mathbb E(K-p)_+\le\Delta$. The expected number of heavy coordinates per test is $\mathbb E[K\one_{\{K>2p\}}]$ by exchanging $E$ and $F$ and counting the same incidences. In fact $a$ occurs in the expansion of $x_s$ precisely when $x_s$ occurs in that of $a$. This is at most $2\Delta$. Hence
\begin{equation}\label{eq:reverse}
 \Pr(\text{bad})\le\frac{5\Delta}{2p},\qquad
 \mathbb E[(p-K)_+\one_{\{\text{bad}\}}]\le\Delta/2 ,
\end{equation}
since a bad test has $K>4p/5$.

For an integer $2\le k\le2p$ put $\alpha=\Pr(\text{good},\, K\le k)$. Under the standing assumptions $\log n\ge p\log p$ and $p$ sufficiently large, we claim that
\begin{equation}\label{eq:rank-tail}
     \alpha\ge 1/\log p\quad\Longrightarrow\quad
            \log n\le k\log p+O\big(p\log(2/\alpha)\big)
\end{equation}
with an absolute constant. Suppose the hypothesis holds.

\paragraph{A simultaneous dimension bound.}
For each $x,E$ let $N$ count the cells $s$ off $E$ that give a good test with $K\le k$. Then $\mathbb E N=\alpha n(n-1)$ and $\mathbb E D_x\le 1+(n-1)p\le np$ by~\eqref{eq:upper-ranks}. Choose $x,E$ with $N>0$ and $D/N\le p/(\alpha(n-1))$, writing $D=D_x$. Such a choice exists since $pN/(\alpha(n-1))-D_x$ has nonnegative mean and is negative when $N=0$. Put
\[
  H=256p/\alpha\ge128nD/N,\qquad
  L=\Span_{\CC}\{P_s:s\text{ a cell}\}.
\]
For a subspace $V$ put $L(V)=\{A\in L:\operatorname{im}A\subseteq V\}$. Maximize $\dim L(V)-H\dim V$ over $V$ and write $P_V$ for orthogonal projection onto $V$, and set $\pi=I-P_V$. A maximum exists since only finitely many dimension pairs occur. Comparison with zero gives $\dim V\le D/H\le N/(128n)$. For any set of cells $U$ put $W_U=\Span\{x_s:s\in U\}$ and $m(U)=\dim\pi W_U$. Then
\begin{equation}\label{eq:hered}
 \dim\Span\{(\pi x_s)x_s^*:s\in U\}
 \le \dim L(V+W_U)-\dim L(V)\le Hm(U).
\end{equation}
Indeed, left multiplication by $\pi$ on $L(V+W_U)$ has kernel $L(V)$. The second inequality follows by the choice of $V$.

Discard cells among the $N$ with $x_s\in V$. This costs at most $n\dim V$ by the row bases. Also discard those failing
\begin{equation}\label{eq:leverage}
                      \sum_{a\in S_s}\|P_Va\|^2\le9p/10 .
\end{equation}
Heavy coordinates contribute at most $4p/5$ in each test. Each $a$ is used as a light coordinate at most $2pn$ times across the rows, so the total light contribution is at most $2pn\dim V\le pN/64$. At most $10N/64$ tests are therefore lost in this second discard. At least $N/2$ cells remain.

For $a\in E$ let $T_a$ consist of the remaining cells using $a$, and put $g_a=\dim W_{T_a}$ and $b_a=\sum_{s\in T_a}|\ip{a}{x_s}|^2$. As in the finite argument, $\sum_a b_a\ge N/2$, $b_a\le n$ and $\sum_a g_a\le kD$. For the last bound apply a basis selected from the remaining projectors to each $a$. Thus some $a$ with $b_a>0$ has $g_a/b_a\le 2kD/N\le kH/n$. With $T=T_a$ we obtain
\[
                  |T|\ge n/(kH),\qquad 1\le m(T)\le kH .
\]

\paragraph{Reducing the coordinate set.}
Start with $U=T$. Within any nonempty $U\subseteq T$ remove groups $A_i$ successively, each consisting of all remaining cells using some chosen coordinate $a_i$. For every such sequence,
\begin{equation}\label{eq:triangular}
                         \sum_i m(A_i)\le Hm(U).
\end{equation}
In fact the matrices $(\pi x_s)x_s^*$ of group $i$ applied to $a_i$ give images spanning $\pi W_{A_i}$, whereas every later matrix sends $a_i$ to zero. Adding groups in reverse order therefore increases the dimension of the matrix span by at least $m(A_i)$ at each step. Apply~\eqref{eq:hered}.

Fix $C=10^4$. At the start of a stage put $m=m(U)$ and $A=\max(CH,m/2)$. Keep $m,A$ fixed throughout the stage. While the current union of supports has size above $A$ and the projected dimension exceeds $m/2$, remove the group using a least used coordinate of that union. Each removal costs at most a fraction $k/A\le1/4$ of the cells then present. There are at most $Hm$ groups by~\eqref{eq:triangular}, since every remaining cell has nonzero projection. At most $2H$ of the groups have projected dimension above $m/2$.

The groups of dimension at most $m/2$ together with the final remainder have total size at least
\[
             |U|(1-k/A)^{2H}\ge |U|\exp(-4kH/A).
\]
Indeed each removal of a larger-dimensional group takes away at most the fraction $k/A$ even if the earlier smaller-dimensional groups are counted as retained. Choose the largest among the smaller-dimensional groups and the final remainder as the next $U$. Its size is at least
\[
                       \frac{|U_{\rm old}|}{1+Hm}\exp(-4kH/A).
\]
Either $m(U)\le m/2$ or its union of supports has size at most $CH$. For if $A=m/2$ then a remainder supported on at most $A$ coordinates also has projected dimension at most $m/2$.

Stop as soon as the union has size at most $CH$, and denote the resulting set by $U_*$. The number of stages is at most $1+\log_2(kH)$. The denominators $1+Hm$ together cost $O((\log p)^2)$ in the logarithm since $H\le256p\log p$. The logarithmic cost of the exponentials is at most
\[
              \sum_{\rm stages}\frac{4kH}{A}
                   \le \frac{4k}{C}(1+\log_2(kH)).
\]
There are at most $(eCH/k)^k$ exact supports in $U_*$. Indeed put $t=k/(CH)<1$ and bound the sum of the binomial coefficients through degree $k$ by $t^{-k}(1+t)^{\lfloor CH\rfloor}$. Their logarithmic number is $O(p\log(2/\alpha))$, using $k\log(p/k)\le p/e$.

If $m(U_*)\le p/20$, then the vectors on each exact support $S$ span a space of dimension at most $19p/20$. To see this, $\dim(V\cap\Span S)\le9p/10$ by~\eqref{eq:leverage}, since the sum there is the trace of the compression of $P_V$ to $\Span S$. The projected span adds at most $p/20$. By Lemma~\ref{l:upper-mass} and $q<p$, comparison with the lower bound on $|U_*|$ gives
\[
 \log n\le \frac{19p}{20}\log p+O(p\log\log p)
                         +\frac{4k}{C}(1+\log_2(kH)).
\]
The last term is below $(p\log p)/100$ for large $p$ since $k\le2p$. This contradicts $\log n\ge p\log p$.

Thus $m(U_*)>p/20$. For stages with $m>2CH$ sum $8kH/m$ geometrically, at cost $O(k)$. There are at most $1+\log_2(40CH/p)=O(\log(2/\alpha))$ further stages since the dimensions at least halve before the last stage. Each of these later stages costs at most $4k/C$ in the exponential. Including the initial loss $\log(kH)$ and the $O((\log p)^2)$ from the denominators gives
\[
                  |U_*|\ge n\exp\big(-O(p\log(2/\alpha))\big).
\]
Each exact support now accounts for at most $kp^{k-1}$ entries by Lemma~\ref{l:upper-mass}. This proves~\eqref{eq:rank-tail}.

\paragraph{Completing the estimate.}
Applying~\eqref{eq:rank-tail} to $k=\lfloor p-u\rfloor$ and using $\log n\ge p\log p$ gives, for some absolute $c>0$ and $0\le u\le p$,
\[
   \Pr(\text{good},\,p-K\ge u)\le 1/\log p+2\exp(-cu\log p/p).
\]
The estimate is automatic when $k<2$. Integrate in $u$ and use~\eqref{eq:reverse} to get $\Delta\le O(p/\log p)+\Delta/2$. Consequently $\Pr(\text{bad})=O(1/\log p)$ and $\mathbb E(K-p)_+=O(p/\log p)$. For a sufficiently large absolute $C'$, the choice $k=\lceil p+C'p/\log p\rceil$ therefore has $\alpha\ge1/2$ by Markov's inequality. Now~\eqref{eq:rank-tail} gives~\eqref{eq:plogp}.

Finally put $w=\log n$ and $l=\log w$. If $p\ge 2w/l$ the asserted bound follows directly. Otherwise $\log p\le l-\log l+\log 2$, so~\eqref{eq:plogp} gives $w/p\le l-\log l+O(1)$. Since $r=(n-1)/p$, this proves the theorem.
\end{proof}

\section{Small pairs and families on cubes}\label{sec:small}

\subsection{Order 27 by changing the row and column coordinates}\label{sec:27}

We use the three-factor formula with local cells in $\FF_3^2$. There are four linear directions, enough to supply the four symbols for two outputs if no directions are reserved for local rows and columns. We choose rows and columns on the full product instead.

Write $H=(\FF_3^2)^3$, $\omega=\ph(1/3)$ and $J(a,b)=(a+b,a-b)$, also acting on each plane of $H$. For $x\in\FF_3^3$ define a point of $A$ by the rule
\[
 (u_j,v_j)=
 \begin{cases}
 (x_j,0)&x_{j+1}=0,\\
 (0,x_j)&x_{j+1}\ne0.
 \end{cases}
 \qquad B=JA.
\]
Indices are cyclic. For each cell label $h\in H$ use the vectors
\[
        27^{-1/2}\big(\omega^{h\cdot a}\big)_{a\in A},
     \qquad
        27^{-1/2}\big(\omega^{h\cdot b}\big)_{b\in B}.
\]
In each plane, writing the components of $h$ as $(\lambda,\mu)$, the four symbols in~\eqref{eq:cycle} are $\lambda,\mu,\lambda+\mu,\lambda-\mu$. Any two determine the plane label. The ray recovery and the product proof of Proposition~\ref{p:cycle} use only that fact, so they apply verbatim.

For row $t$ and column $w$ in $\FF_3^3$, set
\[
                  D(t)_j=(t_j,-t_{j-1}),\qquad h=D(t)+JD(w).
\]
The two index spaces are complementary. Indeed $D(t)=JD(w)$ implies $w_j+2w_{j-1}-w_{j-2}=0$. Summing gives $\sum_jw_j=0$, and substituting this relation back gives $w_j=0$ for every $j$, whence $t=0$.

Put $\pi(u,v)_j=u_j-v_{j+1}$. Then
\[
              D(t)\cdot(u,v)=\sum_j t_j(u_j-v_{j+1})
                            =t\cdot\pi(u,v).
\] On $A$, zero and singletons map to themselves. Nonzero $s,t$ in consecutive positions $j,j+1$ give $(0,t,-s)$ in cyclic order from $j$. For full support the output is $(-x_{j+1})_j$. These are bijections on their respective support sizes.

On $B$ a singleton of value $s$ at $j$ gives $(s,0,-s)$, two consecutive values $s,t$ give $(s-t,t,s)$, and full support gives $(x_j+x_{j+1})_j$. To see that this map is bijective, observe the following disjoint output classes.
\[
\begin{array}{lll}
\toprule
\text{Input}&\text{Output}&\text{Count}\\
\midrule
0&0&1\\
\text{Singleton}&\text{Two opposite nonzeros}&6\\
s=t\ne0\text{ on a pair}&\text{Two equal nonzeros}&6\\
s=-t\ne0\text{ on a pair}&\text{Full, two equal and one different}&6\\
\text{Full, all equal}&\text{Full, all equal}&2\\
\text{Full, two equal and one different}&\text{Singleton}&6\\
\bottomrule
\end{array}
\]
For a pair of inputs the zero or exceptional output position determines the start $j$, and the displayed formula recovers $s,t$. For a singleton input the zero determines $j$ as well. On full support the linear map $x\mapsto(x_j+x_{j+1})_j$ has zero kernel since the cycle is odd and $2\ne0$.

Thus $\pi$ is bijective on both lists. Character orthogonality gives bases when $t$ varies and $w$ is fixed. Since $J$ is symmetric and $J^2=2I$, the other direction interchanges $A,B$ up to an invertible scalar, proving the row conditions as well. This gives $\Mfam_2(27)$.

\subsection{Orders 32 and 64}

Use the group $G=\ZZ_4^2\times\ZZ_2^2$. We use the following factorization from Lv, Zhang and Cao~\cite[Eq.~(4.1)]{LZC}, related to the small-group results of Haanp\"a\"a, \"Osterg{\aa}rd and Szab\'o~\cite{HOS}. Strings list the four coordinates.
\[
\begin{array}{c|rrrrrrrr}
 A&0000&0001&0100&0301&1000&1110&3001&3311\\
 B&0000&0010&1200&1311&2110&2300&3101&3210
\end{array}
\]
Both sets contain zero, generate $G$ and give 64 different sums $a+b$. For $(x,y,z,w)\in G$ put $p=x\bmod2$, $q=y\bmod2$, $u=z\oplus w$, where $\oplus$ is bitwise addition modulo two. In each list $(p,q,u)$ ranges over all eight triples. Holding $p,q$ fixed and toggling $u$ changes $x$ by $2p$ on $A$ and $y$ by $2q$ on $B$, modulo four. For a short check of the sums, encode the three low bits by $c=4p+2q+u$ and the remaining bits by $b=4\lfloor x/2\rfloor+2\lfloor y/2\rfloor+z$. At target $c$ add the point of $A$ labeled $j$ to the point of $B$ labeled $c\oplus j$ for $j=0,\ldots,7$, using bitwise exclusive or. At $c=0,\ldots,7$ the eight resulting strings of $b$ values are
\[
\begin{array}{cccc}
01456723&10763254&65037412&56120347\\
27140536&72631405&34256170&43705261 .
\end{array}
\]
Every string is a permutation. Generation follows on each list by spanning the quotient $G/2G$ over $\FF_2$, as can be checked on the four coordinates modulo two. Indeed a subgroup $K$ with $K+2G=G$ satisfies $K+4G=G$ by substitution.

For order 32 use ten independent bits $r,s,t,\rho,\sigma,b,c,g,h,d$. The row and column indices are
\[
  (r,s,t,\rho,\sigma),\qquad
  (r\oplus b,s\oplus c,t\oplus g,g\oplus h,d\oplus b\oplus c).
\]
They recover all ten bits in the order $b,c,g,h,d$ after reading the row. Put $\zeta=\ph(1/3)$ and set
\[
 \chi=\ii^{rx+sy}(-1)^{tz+\rho p+\sigma q+du},
 \qquad
 L_{\ell,m}(P,Q,u)=\zeta^{\ell u+mP}(-1)^{\ell P+m(Q+uP)} .
\]
Use standard basis vectors $e_{\alpha,\beta}$ of $\CC^4$ and assign
\begin{equation}\label{eq:thirtytwo}
 \frac1{\sqrt8}e_{g,c}\otimes\left(\chi L_{h,b}(p,q,u)\right)_{A},
 \qquad
 \frac1{\sqrt8}e_{h,b}\otimes\left(\chi L_{g,c}(q,p,u)\right)_{B}.
\end{equation}

\paragraph{Products.}
Different outer labels in either output give orthogonality. When both labels are fixed, the $L$ factors are fixed and $\chi$ runs through all 64 characters. Its frequencies are $r+2\rho,s+2\sigma,t\oplus d,d$ in the four coordinates. On the products, evaluation at $(a,b)$ evaluates the character at $a+b$ up to the fixed factors. Hence the products for fixed outer labels are a rephased normalized character table.

\paragraph{Rays.}
The zero point of either list fixes the phase. The factorization into third and fourth roots of unity is unique. The third-root factors at $(P,u)=(0,1)$ and $(1,0)$ recover $\ell,m$. Together with the outer label this recovers $g,c,h,b$. Removing $L$ then gives a character on a generating set, which recovers the six remaining bits.

\paragraph{Rows.}
In the first output fix a row and $g,c$. Only $h,b,d$ vary. In the ratio comparing two entries a change of $b$ contributes $(-1)^q$, with every other factor independent of $q$ at fixed $p,u$. This gives cancellation over $q$. If $b$ agrees and $h$ changes, the ratio at fixed $u$ contains $(-1)^p$ with the other factors independent of $p$. If only $d$ changes, the ratio is $(-1)^u$. In the second output fix $h,b$ in the row. The varying bits $g,c,d$ give the same three cancellations over $p,q,u$ respectively when $c$ changes, when only $g,d$ may change with $g$ changing, and when only $d$ changes.

\paragraph{Columns.}
In the first output fix the column and $g,c$. This fixes $s,t,h$. If $b$ changes, $r$ and $d$ change as well. At fixed $p,q$ toggle $u$. In the ratio, the factor $\ii^{rx}$ changes by $(-1)^p$ since the difference in $r$ is odd. The sign from the $bup$ term changes by the same factor. They cancel each other and the $du$ term reverses the sign. All remaining factors of the ratio are constant under this toggle. If $b$ agrees, only $\rho,\sigma$ may differ, and a nontrivial sign character in $p,q$ sums to zero. In the second output fix the column and $h,b$. Now $g,t,r$ are fixed. A change of $c$ changes $s,d$, with $\ii^{sy}$ and the $cuq$ sign both contributing $(-1)^q$ under the toggle. Again $du$ reverses the sign. When $c$ agrees the cancellation is over $p,q$ as before. This proves $\Mfam_2(32)$.

\paragraph{The known order 64.}
We recall the argument of~\cite[Lemma 4.3]{LZC} to make the numerical inputs explicit. Put $T(x,y,z,w)=(2x,2y,u,u)$. Here
\[
          \ker T=\operatorname{im} T
             =\{(2p,2q,u,u):p,q,u\in\{0,1\}\}.
\]
The three bits $(p,q,u)$ label the cosets of this subgroup, and both $A$ and $B$ are transversals. Hence $T^2=0$ and each of $a+Tb$ and $Ta+b$ takes 64 different values as $(a,b)$ ranges over $A\times B$. In $G^2$ the sets $A\times B$ and $B\times A$ generate the group and their sums exhaust it exactly once. Apply the automorphism $(x,y)\mapsto(x+y,x+Ty)$, invertible since $I-T$ is invertible. Both coordinate projections are now bijective on each image. Index the cells by pairs of characters of $G$ and use the normalized restrictions of each product character to the two images. The zero point and generation recover each character from its ray. The projections give the row and column bases, and the sum property gives the product basis by character orthogonality.

\subsection{Using all local directions on prime-power cubes}\label{sec:all-directions}

We can free both directions normally used for local rows and columns on a prime-power cube. We retain cyclic integer phases in~\eqref{eq:cycle}, using any bijection from field symbols to integers.

\begin{proposition}\label{p:cube}
For every prime power $q\ge3$ other than $5$,
\[
                     \Qmax(q^3)\ge\lfloor(q+1)/2\rfloor .
\]
This is optimal among families using~\eqref{eq:cycle} with common local cell labels. More precisely, assume the $q^6$ cells have a common bijective labeling by triples from sets of size $q^2$, and the two symbols of each output at position $j$ depend only on label $j$. Neither linearity of the symbols nor any particular placement on the grid is required for this upper bound.
\end{proposition}

We first give the elementary arrangement of residues used in the proof.
\begin{lemma}\label{l:pair-residues}
Suppose $N=q-1$, with $q\ge4$ a power of two or $q\ge7$ odd. Write $m=\lfloor N/2\rfloor$ and let $\eta$ be zero for $N$ odd and $N/2$ for $N$ even. There are $m$ triples $(a_0,a_1,a_2)$ in $\ZZ_N^3$, each with a nonzero increment $\rho$, such that
\[
                        a_0+a_1+a_2+\rho=\eta .
\]
For each $j$ the $m$ pairs $\{a_j,a_j+\rho\}$ are disjoint.
\end{lemma}
\begin{proof}
For $q$ a power of two at least four, $m=q/2-1$ is odd. For odd $q$, $m=(q-1)/2$ is even just when $q\equiv1\bmod4$, in which case $q\ge9$.
Suppose first that $m=2h+1$ is odd. Take the $m$ triples
\[
         (i,b,3h-i-b),\qquad 0\le i<m,\quad
                       b=(i+h)\bmod m
\]
using least residues for $b$. Each column permutes $0,\ldots,2h$. The third column lists the evens in decreasing order followed by the odds in decreasing order. Double all three columns, add a fixed offset to the first to give row sum $\eta-1$ modulo $N$, and take $\rho=1$. The disjointness follows from $2m\le N$.

In the remaining case $N=4k$ with $k\ge2$. Form $2k$ rows with three columns
\[
                 (i,i+s,-2i-s)\pmod k,\qquad
                  0\le i<k,\quad s=0,1.
\]
Use least residues. Each symbol occurs twice in each column, since $2i+s$ runs once through $0,\ldots,2k-1$. Join the rows of each such pair of occurrences by an edge. The first two columns alone give a cycle through all $2k$ vertices. For a row $v$ let $h_v$ be its integer row sum divided by $k$.

For an edge $e$ choose a bit $b_e$. At its two ends choose opposite bits $c_{v,e}$. In the entry $x$ belonging to row $v$ and edge $e$ put
\[
                   y=x+k(b_e+2c_{v,e})\pmod{4k}.
\]
In each column the pairs $\{y,y+k\}$ partition $\ZZ_{4k}$, regardless of the choices. We want the sum of the three $y$'s in each row to be $0$ or $k$ modulo $4k$. This holds precisely when
\begin{equation}\label{eq:cube-bits}
       \sum_{e\ni v}c_{v,e}\equiv
       \left\lfloor\frac{h_v+\sum_{e\ni v}b_e}{2}\right\rfloor\pmod2 .
\end{equation}
For fixed $b_e$ the only condition on the right sides is that their sum be congruent to the number $3k$ of edges. Indeed a flip of the two bits on an edge changes the parities at both ends. One can correct the parities from the leaves of a spanning tree towards its root, where the total ensures the final parity.

To obtain this total, vary the two bits $b_e$ on the first and second column edges at a single vertex. Since the cycle has length $2k\ge4$, these edges have just that vertex in common. Summing the total over all four choices gives an odd result. At the common vertex the four terms are
$\lfloor H/2\rfloor$, twice $\lfloor(H+1)/2\rfloor$, and $\lfloor(H+2)/2\rfloor$ for an integer $H$, while every other vertex contributes an even sum. Thus both total parities occur.

For a row with sum $k$ use its $y$'s as the $a_j$ and take $\rho=k$. For sum zero use $a_j=y_j+k$ and $\rho=-k$. Both choices give $\eta=2k$ and preserve the pairs.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:cube}]
For the lower bound at $q=3$ use Section~\ref{sec:27}. In the remaining cases label cells by $h\in(\FF_q^2)^3$. Write $g$ for a generator of $\FF_q^\times$, so $g^\eta=-1$. In each plane a direction $(a,b)$ denotes the linear form $(\lambda,\mu)\mapsto a\lambda+b\mu$. The two directions for an output are used for its symbols with subscripts zero and one in~\eqref{eq:cycle}, in that order. For one output use $(1,0),(0,1)$ at each position. For each triple in Lemma~\ref{l:pair-residues} put
\[
              \tau_j=g^{a_j},\qquad \sigma_j=g^{a_j+\rho}
                   =-\frac{1}{\tau_{j-1}\tau_{j+1}}.
\]
Use $(1,\sigma_j),(1,\tau_j)$ in plane $j$. We have $1+\tau_0\tau_1\tau_2\ne0$, since $\rho\ne0$. At each position all the directions across the family are different. Two distinct directions determine a point, and at most one direction vanishes on a nonzero difference. These are precisely the facts used in the proof of Proposition~\ref{p:cycle} for ray recovery and product orthogonality. We will verify the row and column conditions separately. The number of outputs is $m+1=\lfloor(q+1)/2\rfloor$.

Take distinct nonzero $b_0,b_1,b_2\in\FF_q$. At row $r$ and column $w$, both in $\FF_q^3$, set
\[
              h_j=(r_j+b_jw_j,\ r_{j-1}+b_jw_{j-1}).
\]
The two appearances of each $(r_j,w_j)$ with distinct coefficients give a bijection. Between cells in the same row or column a direction $(a,b)$ in plane $j$ thus acts on the varying index by the form $ae_j+be_{j-1}$, up to a nonzero scalar. For fixed row the scalar is $b_j$ and for fixed column it is one, in both cases common to the two directions at $j$. Here $e_j$ denotes coordinate evaluation, with indices cyclic.

In any one output write $V_j,U_j$ for the resulting forms of the symbols with subscripts zero and one, ignoring the common scalar. The $U_j$ form a basis, and
\[
              \Span(U_{j-1},V_j)=\Span(U_{j-1},U_{j+1}) .
\]
For the first output this follows from $V_j=e_j=U_{j+1}$. For the others the determinant is $1+\tau_0\tau_1\tau_2$, and
$V_j=\sigma_jU_{j-1}+\tau_{j+1}^{-1}U_{j+1}$.

Finally, for a nonzero line difference let $\delta_{j,0},\delta_{j,1}$ indicate vanishing of $V_j,U_j$. Expansion of the trace in Proposition~\ref{p:cycle} gives $q^3$ times the inner product as
\[
 q^3\prod_j\delta_{j,1}
                +q^2\sum_j(\delta_{j,0}-\delta_{j,1})\delta_{j-1,1}.
\]
The first term vanishes by independence. In the sum one can replace $\delta_{j,0}\delta_{j-1,1}$ by $\delta_{j+1,1}\delta_{j-1,1}$ by the span identity. These terms and the subtracted terms run over the same three unordered pairs. Thus the inner product vanishes.

For optimality with common labels, compare two cells differing only at position $j$. If both symbols of an output agree there, two rays coincide. Thus the two symbols give a bijection on that local label set. By the trace formula the inner product in this comparison equals
\[
             \frac{\delta_{j,0}+(q-1)\delta_{j,1}}q.
\]
It is nonzero if either symbol agrees. Pairwise product orthogonality therefore ensures that no two symbols among the $2r$ at position $j$ can agree simultaneously on two different labels. Fix one of the $q^2$ labels. Each symbol agrees with it on $q-1$ others, and these sets are disjoint. Hence $2r(q-1)\le q^2-1$, as claimed.
\end{proof}

\section{Ingredients for the explicit cutoff}\label{sec:inputs}

\subsection{A switch using classical companions}

A classical companion of a quantum square is a classical Latin square orthogonal to it. Within each symbol class the quantum vectors then form a basis, and conversely. Write $\Rfam(b)$ if a maximal quantum square of order $b$ has two mutually orthogonal classical companions. This is maximal $2$-resolvability in~\cite{ZC}. The following construction, motivated by~\cite[Theorem 4.2]{LZC}, needs just one companion in the first factor.

\begin{lemma}[Asymmetric switch]\label{l:asym-switch}
Suppose a maximal square of order $a\ge2$ has one orthogonal
classical companion. If $\Rfam(b)$ holds with $b\ge3$, then
$\Mfam_2(ab)$ holds.
\end{lemma}
\begin{proof}
Use pairs of rows and pairs of columns. At cells $p,q$ of the two
factors write $v_p,w_q$ for the quantum entries, $X_p$ for the first
companion and $L_0(q),L_1(q)$ for the second pair of companions.
Choose distinct roots of unity $\eta_p$, one per first cell.
Use $v_p\otimes w_q$ and the vector with coordinates
\[
  (ab)^{-1/2}\ph\left(\frac{sX_p}{a}
              +\frac{tL_{[s\ne0]}(q)}{b}\right)\eta_p^{[t=0]},
     \qquad 0\le s<a,\quad 0\le t<b.
\]
The first ray recovers both factors. In the second, comparing $t=2,1$
at $s=0,1$ recovers both $L$ symbols, hence $q$. Comparing $t=0,1$
at $s=0$ now recovers $\eta_p$, hence $p$.

The first output has line bases by tensoring. Compare distinct cells in a common row or column, or with nonorthogonal first vectors. A change of $p$ forces $X$ to change, and a change of $q$ forces both $L$ symbols to change. On a line this follows by the Latin property. In the nonorthogonal case both local inner products are nonzero, so the companion property gives the same conclusion. In the second inner product the sum over $t$
after removing the $s$-phase is
\[
          \overline{\eta_p}\eta_{p'}-1+b[q=q'].
\]
It is independent of $s$. If $p\ne p'$, summing over $s$ gives zero.
If $p=p'$, the displayed expression already vanishes. This proves the line conditions, and the $(ab)^2$ orthogonal unit product vectors form a basis by dimension.
\end{proof}

\paragraph{Two companions at odd prime powers $q\ge9$.}
We recall the field argument related to~\cite{BSlarge,LZC}. Let $U\subset\FF_q^\times$ be the nonzero squares. Fix distinct $\alpha,\beta\in U$ and put $f(x)=\alpha x$ on $U$ and $f(x)=\beta x$ elsewhere. This permutes the field. For any nontrivial additive character $\chi$ use the vectors
\[
        q^{-1/2}\big(\chi(rx+cf(x))\big)_{x\in\FF_q}
\]
in row $r$ and column $c$. They have line bases by character orthogonality. Their rays are distinct. Indeed the coordinate $x=0$ fixes the phase, and the graph of $f$ generates $\FF_q^2$ additively. Each of the two multiplicative classes spans the field over its prime field by size, so the graph spans both directions of slopes $\alpha$ and $\beta$. A character identically one on the graph must therefore be trivial.

For $v\in U\setminus\{1,\alpha/\beta\}$ set
\[
               d=(\alpha-v\beta)/(1-v).
\]
Since $(\alpha-d)/(\beta-d)=v$, the map $f(x)-dx$ permutes the field. Thus $r+dc$ is a classical companion. The fractional linear map gives at least two distinct nonzero $d$, proving $\Rfam(q)$.

\paragraph{One companion at orders seven and eight.}
At order seven let $f(x)=x$ on the nonzero squares of $\FF_7$
and $f(x)=2x$ elsewhere. Use the normalized vectors with exponents
$(rx+cf(x))/7$ over $x\in\FF_7$, and the companion $r+3c$.
Both $f(x)$ and $f(x)-3x$ permute the field. This gives the three
kinds of bases, and the graph contains zero and spans the plane.

At order eight identify $0,\ldots,7$ with triples of bits, least
significant bit first. Use the binary dot product $\langle x,y\rangle$
as a bit, and use $\oplus$ for binary addition. Let $T$ multiply by
$z$ in $\FF_2[z]/(z^3+z+1)$ in the same bit order. For row $r$,
column $c$, take the companion $r\oplus c$. With
$\omega=\ph(1/3)$ the entry at coordinate $x$ is
\[
 \frac{(-1)^{\langle r,x\rangle+\langle c,Tx\rangle}}{\sqrt8}
 \omega^{\langle c,1\rangle\langle x,7\rangle
         +\langle c,4\rangle\langle x,5\rangle
         +\langle r,4\rangle\langle x,2\rangle}.
\]
The zero coordinate fixes the phase. The signs and third roots are
separately recoverable. Since the three masks $7,5,2$ give distinct
nonzero binary linear forms, their indicator functions are linearly
independent over $\FF_3$. Indeed their Gram matrix has diagonal $4$
and off-diagonal $2$, with determinant $32$. Thus the third roots
recover the bits of $c$ with masks $1,4$ and the bit of $r$ with
mask $4$. The sign at $x=4$, using $T4=3$, gives the remaining
bit of $c$. The other signs then determine $r$.

On each of the three kinds of lines, the eight cell vectors form the
rows of a square matrix. Compare columns $x,x'$ of this matrix, and
set $h=x\oplus x'\ne0$. For fixed $r$, fixed $c$ and fixed
$r\oplus c$, respectively, translate the free variable by the
following masks. In the third case translate both variables.
\[
\begin{array}{c|rrrrrrr}
h&1&2&3&4&5&6&7\\ \hline
r\ \text{fixed}&2&4&2&2&1&1&4\\
c\ \text{fixed}&1&2&1&4&1&2&1\\
r\oplus c\ \text{fixed}&2&2&1&2&4&1&2
\end{array}
\]
In each column ratio the translation reverses the sign and leaves
the third root unchanged. To check a mask, its dot product with
$Th,h,h\oplus Th$, respectively, is one. A bit in the third-root
exponent needs to be held fixed only if the corresponding mask
$7,5,2$ has dot product one with $h$. The table meets those
conditions. The column inner products vanish in pairs, so each
matrix is unitary.

\subsection{Classical inputs and a construction with three factors}

For the finite proof we use $\Cfam_2(k)$ for $k\ge3$, $k\ne6$, and $\Cfam_3(k)$ for $k\ge4$, $k\notin\{6,10\}$. For $\Cfam_4(k)$ we use $k\ge5$, $k\notin\{6,10,22\}$. These ranges are recorded in~\cite[Lemma 1.1(3)--(5)]{Han}. Section~\ref{sec:basecheck} gives a constructive check.

An incomplete classical pair of ordinary size $v$ and hole size $s$ consists of words in four coordinates, each with $v$ ordinary and $s$ extra symbols. Every projection onto two coordinates lists every ordered pair once except those in which both symbols are extra, which never occur. Thus the row and column coordinates leave a blank $s$ by $s$ subsquare. Heinrich and Zhu~\cite{HZ} give these pairs for $s\ge1$, $v\ge2s$ and $(v,s)\ne(5,1)$. See also~\cite[Lemma 2.4(2)]{Han}.

\begin{lemma}[Inflating an incomplete pair]\label{l:inflate}
Suppose $\Mfam_2(a)$ with $a\ge2$. For the preceding $v,s$, $\Ifam_2(av,as)$ holds.
\end{lemma}
\begin{proof}
Replace each symbol of the incomplete classical pair, including each hole symbol, by a group of size $a$. Place a copy of $\Mfam_2(a)$ at every present word, using the indicated groups of the four coordinates. The two-coordinate covering gives all the required row, column and product bases. Separate rays in each group by Lemma~\ref{l:separate}. Here $as\ge2$.
\end{proof}

We next construct incomplete pairs even when no smaller maximal pair is available to inflate. Each output stores one symbol of the middle cell in its support and phases, and the other in the phases of a separate tensor factor. The switch in the last factor makes comparisons between different cells orthogonal in at least one output.

\begin{lemma}\label{l:layers}
Let $\Cfam_2(u)$ and $\Cfam_4(k)$ hold, with $u\ge3$ and $k\ge5$.
Use either $\Cfam_2(v)$ with $s=0$, or two incomplete classical squares
of order $v+s$ with common hole $s>0$ in the four-coordinate sense.
Assume $v\ge2$. If $s=1$, assume also $k\in\{11,13\}$. Then
\[
                        \Ifam_2(uvk,usk)
\]
holds. In particular, if $u,v\ge3$ and $k\ge5$, then $\Cfam_2(u),\Cfam_2(v),\Cfam_4(k)$ imply $\Mfam_2(uvk)$.
\end{lemma}

\begin{proof}
Write $n=v+s$ and $\ph_j(x)=\ph(x/j)$. Use tuples of three
rows and tuples of three columns, with local orders $u,n,k$. A row or
column is extra precisely when its middle index is extra. Use the
classical output symbols
\[
             (X,Y),\qquad (Z,W),\qquad (L_0,L_1,M_0,M_1)
\]
at the three cells. Number the symbols from zero, with the $s$ extra
symbols last in the middle factor. In that alphabet use the ordinary
and extra sets as separate blocks, dropping an empty block.

For $0\le a<u$ put
\[
            A_a(X,W)=u^{-1/2} \ph_u(aX)\ph_n([a=2]W).
\]
For the first output take the block containing $Z$, of size $B$,
and let $z$ be the index of $Z$ within it. In this block, for
$0\le b<B$ and $0\le t<k$, put
\[
 P_{b,t}(Z,Y)=(Bk)^{-1/2}\,
          \ph_B(bz)\ph_u([t=0]Y)\ph_k(t L_{[b\ne0]}).
\]
Use $A(X,W)\otimes P(Z,Y)$ in the indicated block and zero elsewhere. The case $B=1$ will require one alteration below.
For the second output interchange $X,Y$ and $Z,W$ and replace $L$ by
$M$ in the same formula. Each vector has norm one and the two block
dimensions in each output are $uvk,usk$.

First consider the formula on blocks of size at least two.
The ray of $A$ recovers $X,W$ by comparing $a=1,2$ with $a=0$.
In the ray of $P$, comparing $t=2$ with $t=1$ first for $b=0$ and then
for $b=1$ recovers $L_0,L_1$, hence the last cell. The ratios at
$t=0,1$ for $b=0$ and at $b=1,0$ for $t=0$ now recover $Y$ and $z$.
The support identifies the block, so the first ray determines the
cell. The other output has the same recovery property.

For two cells let $\Delta$ denote a difference and let $\delta_i$
indicate agreement of their $L_i$ symbols. In a common block the
unnormalized inner product in the $P$ factor is
\[
       \sum_{b=0}^{B-1} \ph_B(b\Delta z)
       \big(\ph_u(\Delta Y)-1+k\delta_{[b\ne0]}\big).
\]
In different blocks the inner product vanishes. We use three consequences
of the formula. When the last cell is unchanged or both $L$ symbols
differ, a nonzero inner product requires $Z=Z'$. When both $L$ symbols
differ it also requires $Y\ne Y'$. Finally a nonzero $A$ inner product
with $W=W'$ requires $X=X'$, by summing over $a$.

In a common row or column the last cell either agrees or changes
both $L$ symbols. Thus a nonzero first inner product forces $Z=Z'$,
so the middle cell agrees and $W=W'$. Now $X=X'$ forces agreement
of the first cell, hence $Y=Y'$, which also forces agreement of the
last cell. This proves line orthogonality, and the same argument
applies to the second output.

For the product suppose both inner products are nonzero. If the last
cell changes, at least one of the pairs $L_0,L_1$ and $M_0,M_1$
changes both its symbols. Say it is the first. Then $Z=Z'$ and
$Y\ne Y'$, contradicting the second $A$ factor. The other possibility
is symmetric. If the last cell agrees, the two sums give $Z=Z'$ and
$W=W'$. Both $A$ factors then give $X=X'$ and $Y=Y'$, as required.

When $s=1$, the formula on a singleton block never uses $L_1$ or, in the second output, $M_1$. To recover the last cell, we modify it as follows. Over $\FF_k$ with local row
$r$ and column $c$ use $r+dc$ for the four symbols, in the order
$d=8,18,4,9$. These slopes are distinct and nonzero modulo both 11 and 13, so the four squares are mutually orthogonal. Use the same indexing in all blocks.
Let $f(t)=t$ on the nonzero squares and $f(t)=3t$ elsewhere.
For a singleton block replace $tL_{[b\ne0]}$ by $rt+cf(t)$ in the
first output, or $tM_{[b\ne0]}$ by $rt+2cf(t)$ in the second.
In both fields $3$ is a square ($5^2$ in $\FF_{11}$ and $4^2$ in $\FF_{13}$), while $2$ is a nonsquare. Thus the three points $(t,f(t))$ for $t=1,2,3$ are not collinear.
Thus the ratios at nonzero $t$ determine $r,c$, and the coordinate
at zero recovers $Y$ or $X$ as before.

The maps $t,f(t),f(t)-4t,f(t)-9t$ are permutations. The pairs of coefficients on the two multiplicative classes are $(1,1),(1,3),(-3,-1),(-8,-6)$. All coefficients are nonzero and the ratios are squares. With $Y=Y'$, the $P$ factors in the singleton block of the first output are therefore orthogonal for distinct last cells
in a common line or agreeing in either $M$ symbol. With $X=X'$,
the singleton block of the second output has the same property for the two $L$ symbols,
since $2\cdot4=8$ and $2\cdot9=18$ in $\FF_k$.

On a line, two entries in the first singleton already have $Z=Z'$,
so the middle cell agrees, then the first cell must agree for a
nonzero inner product. The singleton orthogonality just proved
handles the last cell. For the product, suppose the first block
is the singleton at both cells. Since $Z=Z'$, nonvanishing of the
second $A$ product gives $Y=Y'$. The $W$ symbols are ordinary,
since an extra-extra output pair is absent. If the last cell
changes, nonvanishing of the first singleton product forces both
$M$ symbols to differ. The ordinary second $P$ sum now forces
$W=W'$ and $X\ne X'$, contradicting the first $A$ product.
If the last cell agrees, the second $P$ sum forces $W=W'$, and
the first $A$ product gives $X=X'$. The second singleton case
follows by symmetry. A change of block always gives orthogonality
in that output.

Finally every ordinary line has $unk$ entries. Each extra line
has $uvk$ entries, all in the ordinary output block by the middle
classical pair. No product lies outside the sum of the three allowed
tensor blocks. Their total dimension is $(unk)^2-(usk)^2$, precisely
the number of filled cells. Thus all the orthogonal systems are bases
of the prescribed spaces. Any positive hole has size $usk>1$.
\end{proof}

\section{An explicit cutoff for pairs}\label{sec:cut}

\subsection{A bound without a search}

We first prove $\Mfam_2(n)$ whenever $n\ge5639$. At ordinary size $80$ we have weights $0,1,40$. For $0$ and $40$ use Lemma~\ref{l:layers} with $(u,v,k,s)=(4,4,5,0)$ and $(4,4,5,2)$. For weight one delete from $81=3\cdot3\cdot9$, using the same lemma.

Choose $5\le y\le84$ with $9y\equiv n\bmod80$, possible since $\gcd(9,80)=1$. Add 80 to $y$ if it equals 6, 10 or 22. Now $y\le102$ and $\Cfam_4(y)$ holds. Thus $h=3\cdot3\cdot y\le918$ admits a pair by Lemma~\ref{l:layers}. Write $h=40a+b$, $0\le b<40$. Then $a+b\le60$, since $a\le22$ and $a=22$ forces $b\le38$. The integer
\[
           k=(n-h)/80\ge(5639-918)/80>59
\]
is large enough for $a$ weights of size 40 and $b$ unit weights. Use zeros for the remaining slots. Now $\Cfam_3(k)$ holds. Theorem~\ref{t:weight} followed by filling the hole gives the required pair.

\subsection{Two deductions in the finite proof}

The smaller cutoff uses several ordinary sizes. For example, take $1382=90\cdot11+392$. Delete one cell at $91=7\cdot13$, available from Lemma~\ref{l:asym-switch}. At size 90 take also weights 30 and 45 from Lemma~\ref{l:layers} with $(u,v,k,s)=(3,6,5,2),(3,6,5,3)$. Since
\[
                       392=2\cdot1+30+8\cdot45,
\]
all eleven slots are positive. Thus $\Ifam_2(990,392)$ follows without a complete pair at 90. The filler $392=4\cdot14\cdot7$ follows from Lemma~\ref{l:layers}.

The singleton modification of that lemma is used, for instance, at $1318=195\cdot5+343$. Here $343=45+2\cdot65+78+90$, with the following inputs.
\[
\begin{array}{c|rrrr}
\text{Weight}&u&v&k&s\\ \midrule
45&3&13&5&3\\
65&5&3&13&1\\
78&3&5&13&2\\
90&3&13&5&6
\end{array}
\]
Again all positions are used. The order $7^3$ provides the filler.

\subsection{Finite certificate and infinite continuation}

Write $(m,d)$ for $\Ifam_2(m,d)$, with $(m,0)$ meaning $\Mfam_2(m)$ and $(1,0)$ the trivial filler. The certificate is a list of $1285$ records, each justified by the following rules using only earlier records and the specified inputs. Put $P=\{11,13,17,19,23,29,41\}$.
\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
Rule & Uses & Justification\\
\midrule
\texttt{unit} &1&$(1,0)$\\
\texttt{layer}&295&Lemma~\ref{l:layers}, complete or incomplete\\
\texttt{switch}&33&Lemma~\ref{l:asym-switch}, $a\in P\cup\{7,8\}$ and $b\in P$\\
\texttt{delete}&19&Lemma~\ref{l:delete}, remove one cell\\
\texttt{scale}&5&Lemma~\ref{l:scale}, positive hole\\
\texttt{inflate}&1&Lemma~\ref{l:inflate}, $(a,v,s)=(45,3,1)$\\
\texttt{weigh}&466&Theorem~\ref{t:weight}\\
\texttt{fill}&465&Lemma~\ref{l:delete}, insert a complete filler\\
\bottomrule
\end{tabular}
\end{center}
For \texttt{weigh}, the recorded positive weights with their multiplicities must sum to the claimed hole size and occupy at most $k$ slots. If fewer than $k$ slots are used the ordinary size with zero hole must already be proved. The master size must pass the $\Cfam_3$ test. Of the 52 steps with all slots occupied, six have no earlier record of a complete pair at the ordinary size.

For the infinite continuation use ordinary size 120, with weights
\[
                           0,\ 1,\ 30,\ 40,\ 48,\ 60 .
\]
Weight one comes from $121=11^2$. The others follow from Lemma~\ref{l:layers}. For each residue $j$ modulo 120, the certificate gives $k_j\ge11$ and a filler $h_j\equiv j\bmod120$ with either $h_j=0$ or $\Mfam_2(h_j)$. It represents $h_j$ with at most $k_j$ positive weights. Hence all orders
\[
                 N_j+120t,\qquad N_j=120k_j+h_j,\qquad t\ge0
\]
are covered by padding with zeros, since every master order $k_j+t\ge11$ is available. The largest $N_j$ is
\[
        N_{14}=4214=120\cdot24+1334,\qquad
                  1334=30+2\cdot40+3\cdot48+18\cdot60.
\]
Thus every order from $4214-120+1=4095$ belongs to a progression. For each $j$ it remains to check the integers $n\equiv j\bmod120$ with $1239\le n<N_j$. There are 539 such integers in total. Each has a complete record. In particular $1239=3\cdot59\cdot7$ follows from Lemma~\ref{l:layers}. This proves the positive assertion of Theorem~\ref{t:pairs}. No failure of a search is used to infer nonexistence.

\subsection{An independent way to reproduce the coverage}

The program \texttt{build\_certificate.py} generates the records, and \texttt{check\_certificate.js} and \texttt{check\_alt.py} verify their premises independently. The JavaScript program also extracts a derivation for any specified order above the cutoff, including the endpoint. We give a short alternative calculation here so that the finite argument can be reproduced without handling the file format. It is implemented in \texttt{coverage.py}.

Let $F$ be a set of complete orders and $D_m$ a set of available positive weights at size $m$. Start with 1 and the products from the \texttt{switch} row in $F$. Add all complete outputs of Lemma~\ref{l:layers} up to 4094 with $k\le67$. For $uvk\le364$ and $k\le67$, add $usk$ to $D_{uvk}$ by the same lemma, using only
\[
\begin{aligned}
(v,s)\in\{&(3,1),(4,1),(4,2),(5,2),(6,2),(6,3),(7,2),(7,3),\\
          &(8,2),(9,2),(10,3),(11,5),(13,2),(13,3),(13,5),(13,6)\}.
\end{aligned}
\]
Use the classical tests of Section~\ref{sec:inputs}, including the restriction at $s=1$. Perform the following additional steps.
\begin{enumerate}
\item Add 1 to $D_m$ when $2\le m\le364$ and $m+1\in F$. Scale weight one at 44 by $3,5,7$, at 80 by 4 and at 98 by 3. Add 45 at 135 by inflation and 82 at 320 by weighting with $1,1,40,40$ at 80.
\item For $80\le m\le364$ let $E_m=D_m\cup\{0\}$ if $m\in F$ and $E_m=D_m$ otherwise. Form $H_{m,0}=\{0\}$ and
\[
           H_{m,k+1}=\{h+d:h\in H_{m,k},\ d\in E_m\}.
\]
Go up to $\lfloor4094/m\rfloor$. Twice, using the current $F$ at the start of each pass, adjoin every $mk+h\le4094$ with $h\in H_{m,k}\cap F$ and $\Cfam_3(k)$ for $k\ge4$.
\item For $m=120$ continue the recurrence through $k=35$. For each residue $j$ take the least $120k+h$ in that residue with $11\le k\le35$ and $h\in H_{120,k}\cap(F\cup\{0\})$. Check that all these minima exist, their maximum is 4214 and all earlier integers in each residue starting at 1239 belong to $F$.
\end{enumerate}
This recurrence counts the exact number of slots even when no zero weight is available.

\subsection{Verification of the classical inputs}\label{sec:basecheck}

The classical results invoked in Section~\ref{sec:inputs} admit a further check for the precise ranges in the certificate. We describe it to separate the inputs that depend on large existence theorems from those that can be reconstructed directly. An array with six coordinates in this paragraph means a classical system of words with the property of Section~\ref{sec:cycle}, equivalent to four mutually orthogonal Latin squares.

\paragraph{Finite witnesses.}
The Python verifier develops explicit words and checks all six coordinate pairs for each of the 17 distinct incomplete inputs (the 16 listed above and one for order 10). In a cyclic development the $u$ ordinary symbols have labels in $\ZZ_u$ and the $s$ hole symbols are fixed. Every starter has at most one hole symbol. Translating its ordinary symbols by a common group element gives $u$ words. The check compares all projections with the exact complements of the hole squares. The additional instance $(u,s)=(9,1)$ gives $\Cfam_2(10)$ on filling its hole. The orders 3 and 4 needed for the weaker classical conditions come from fields.

For $\Cfam_4$ the verifier constructs six-coordinate arrays for every $5\le v\le487$ other than 6 and 10. The 481 arrays use 235 direct primary-factor cases, 22 explicit bases, 106 further products and 118 weighted constructions. The certificate does not invoke $\Cfam_4(22)$, but the supplementary reconstruction at 22 uses four squares even where only two or three are needed. The numerical bases include normalized data from the SageMath design database~\cite{Sage} and the order-22 construction of~\cite{Rosin}. The file \texttt{verification/INPUTS.md} identifies the data and the transformations. In particular at order 22, developing 23 words over $\ZZ_{21}$ with a fixed extra symbol, then adding the constant extra word, gives $484$ words. Each of the 15 projections is verified to be a bijection. The expanded run checks all $579\,284\,010$ projected pairs across the 481 arrays.

\paragraph{Classical recursion.}
For completeness, take an eight-coordinate classical master of order $k$, retaining six ordinary coordinates. Select $s$ symbols of its seventh coordinate and $t$ of its eighth. Allocate $m$ ordinary positions per ordinary symbol and a separate extra point for each selected symbol. In a word meeting $e=0,1,2$ selections, take a six-coordinate array of order $m+e$. Map $e$ words differing everywhere to the extra constant words and remove them. For $e=2$, after fixing the first word there are
\[
           (m+2)^2-1-6(m+1)=(m+1)(m-3)>0
\]
choices for the second when $m\ge5$. Indeed the six sets of other words agreeing in a coordinate are disjoint. Pair coverage by the master supplies all pairs except those internal to one of the two extra groups. Fill each nonempty group with a six-coordinate array of its size. This gives order $mk+s+t$. An ingredient for a value of $e$ is needed only if some word meets that many selections.

For $v\ge488$ choose an integer $k$ coprime to 30 in
\[
                         [v/8,(v-11)/7].
\]
The length $(v-88)/56$ exceeds six, the largest gap between consecutive integers coprime to 30. The master exists by the primary-factor test since the prime factors of $k$ are at least seven. Set $m=7$, $s=v-7k$ and $t=0$. Now $11\le s\le k<v$ and only the field orders 7 and 8 are needed locally. Induction supplies the filler of order $s$. This proves the unbounded classical premise for the progressions from the finite arrays as well.

\section{Exclusion through order eight}\label{sec:obstruction}

\subsection{Orders two through seven}

The support method below is motivated by Ball and Simoens~\cite{BS}. Proposition~\ref{p:upper} already excludes orders through six. We include them in the first enumeration as checks.

Compare two distinct grid rows. In each square the two bases have a unitary transition matrix. Let $U,V$ be the two zero-one support matrices, indexed by grid columns on both sides. They have zero diagonal by column orthogonality and disjoint supports by product orthogonality. Every row and column has weight at least two by maximality, and therefore at most $n-3$. In either matrix two different rows have supports intersecting in zero or at least two positions, since a single nonzero term cannot cancel. The same holds for columns. Each support has a perfect matching by the determinant.

Regard each support as a bipartite graph. A component has equally many vertices on each side by the matching. Its size below counts one side. Exhaustion of the preceding necessary conditions gives
\[
\begin{array}{crl}
\toprule
n&\text{Labeled ordered pairs }(U,V)&
   \text{Component sizes in each matrix}\\
\midrule
2,3,4,5&0&\text{none}\\
6&270&2,2,2\\
7&47\,250&2,2,3\\
\bottomrule
\end{array}
\]

Here is the complete enumeration procedure implemented in \texttt{supports.cpp}. For row $i$ enumerate disjoint subsets of $\{0,\ldots,n-1\}\setminus\{i\}$, each of size at least two. Reject a singleton intersection with any earlier row in the same matrix. For a column with current counts $a,b$ the number of unprocessed rows off its diagonal must be at least $\max(0,2-a)+\max(0,2-b)$. At completion check the column weights, the column intersections and the two matchings. Record the component sizes by graph traversal.

For speed, in row zero with weights $a,b$ we take the first $a$ nonzero indices for $U$ and the next $b$ for $V$. Simultaneous permutations of both index sets fixing zero carry any such choice to any other and preserve every test. Thus the number of completions is multiplied by
\[
                   \frac{(n-1)!}{a!\,b!\,(n-1-a-b)!}.
\]
The reported counts retain the labels.

\begin{lemma}\label{l:geometry}
If every transition between different rows of a maximal square has all components of size at most three, a component of size two cannot occur.
\end{lemma}
\begin{proof}
Suppose rows $E,P$ share a component of size two. It gives a common space $W$ with bases $e_1,e_2$ in $E$ and $p_1,p_2$ in $P$. Both $p$ vectors use both $e$ vectors.

Compare a third row $R$ to $E$. If $e_1,e_2$ are in different components then each $p$ vector uses at least four vectors of $R$, since the two expansions have disjoint supports of size at least two. This exceeds the component bound for the transition from $P$ to $R$.

If the two $e$ vectors lie in a component of size three with a third vector $e_3$, the corresponding $R$ triple spans $W\oplus\CC e_3$. Each $p$ vector uses at least two members of that triple and the supports intersect. Together they use all three, since an unused member would be the ray of $e_3$. They therefore belong to one component of size three in the $P,R$ transition. Its third $P$ vector is in $W\oplus\CC e_3$ and perpendicular to $W$, again repeating the ray of $e_3$.

The only remaining case is a size-two component spanning $W$. Every row thus splits into vectors in $W$ and in $W^\perp$. In the grid column containing $e_1$, a basis must have a second member in $W$. This repeats the ray of $e_2$, a contradiction.
\end{proof}
At orders six and seven every possibility in the table has a two-block and no larger block than three. This contradicts Lemma~\ref{l:geometry}.

\subsection{Order eight}\label{sec:eight}

For order eight the preceding test admits larger components. We compare \emph{three} grid lines, namely a row $E$ and two columns $A,B$. This gives an exclusion for arbitrary complex entries.

For a vector in one square, its support in a line is the set of members of that line having nonzero inner product with it. A cell gives a pair of such supports. The following test is central. If two vectors have supports $S,T$ in a common orthonormal basis, then
\begin{equation}\label{eq:overlap}
 |S\cap T|=0\ \Longrightarrow\ \text{orthogonal},
 \qquad
 |S\cap T|=1\ \Longrightarrow\ \text{nonorthogonal}.
\end{equation}
This follows by expanding the inner product in the basis. We leave both possibilities open for larger intersections.

\paragraph{The catalog.}
List the supports of $A$ in $E$, with members of $A$ indexing rows and those of $E$ indexing columns. Their one common cell has a singleton support in both directions. On removing its row and column we obtain two disjoint $7$ by $7$ supports. They encode one ternary matrix with colors $0,1,2$ for neither, first or second. For each of the two nonzero colors require the following.
\begin{enumerate}
\item Every row and column has weight at least two. Every pair of distinct rows, and every pair of distinct columns, avoids a singleton intersection.
\item Any set of $t$ rows meets at least $t$ columns. In case of equality all other rows avoid those columns.
\end{enumerate}
Indeed, two remaining cells on opposite lines are distinct, so a weight of one would repeat a ray. The second test holds because $t$ orthonormal vectors in $t$ coordinates span the entire coordinate subspace.

Two such arrays have the same type if independent row and column permutations identify them. We can also exchange the two squares, or transpose the grid and exchange the roles of the intersecting lines. The latter operation transposes their support matrix. We call the orbits under the two further operations classes.

\paragraph{Extension test.}
Put the common cell of $A,E$ first on both lines. Restore the singleton row and column in the two colors, obtaining matrices $P_1,P_2$ with $P_\ell(i,j)=1$ for nonorthogonality of $A_i,E_j$ in square $\ell$. Fix one of the seven other members $E_k$ of $E$. The grid column $B$ through $E_k$ has $B_0=E_k$. Try all types belonging to active classes for $B,E$, in both color orders and both orientations, inserting the singleton in row zero and column $k$. Denote the two resulting supports by $Q_1,Q_2$. Try all permutations of the seven columns before insertion. We can leave the other seven members of $B$ in sorted order since we will allow the correspondence of their grid rows with those of $A$ to vary freely.

Seek disjoint supports $Z_1,Z_2$ for $B$ in $A$. Require all rows and columns to have weight at least two in each color and forbid singleton intersections between two rows or two columns of either color. Require a common zero at $(0,0)$ and at least one common zero in positions $1,\ldots,7$ of each other row and column. The latter is necessary because the two members in a common grid row must be orthogonal in both squares. We need not test that the common zeros admit a simultaneous choice of a full diagonal.

Test~\eqref{eq:overlap} must hold no matter which of the three bases we expand in. More explicitly, define $F(D,P,Q)$ to mean that
\[
  (PQ^{\mathsf T})_{ij}=0\ \Longrightarrow\ D_{ij}=0,\qquad
  (PQ^{\mathsf T})_{ij}=1\ \Longrightarrow\ D_{ij}=1.
\]
Use ordinary integer multiplication. In each color, dropping the subscript, require
\[
 F(Z,Q,P),\qquad F(Q,Z,P^{\mathsf T}),\qquad
 F(P,Z^{\mathsf T},Q^{\mathsf T}).
\]
The three products count intersections of supports in $E,A,B$ respectively.

The search can be performed with sixteen lists, one for each row and column of the ternary matrix $Z$. For a row enumerate pairs of disjoint subsets of eight positions satisfying the weight and common-zero conditions. Retain the row if it meets the first two $F$ tests for that row. For a column use the first and third tests. Branch on a shortest remaining list, pruning all other lists by the singleton rule on parallel lines and equality at the crossing for perpendicular lines. An empty list fails the branch. This procedure tries every possible $Z$ subject to the stated tests.

\paragraph{Elimination.}
Start with all classes active. To keep a class, for each $k$ require at least one extension using an active class for $B,E$. Repeat for the transpose of the representative. The tests commute with independent permutations of the reduced lines and swapping the colors. In particular it suffices to do this for one representative and its transpose. Any actual solution retains all its classes after every round. A witness for each test is given by the corresponding lines of the solution, with the grid transposed when needed.

\begin{center}
\begin{tabular}{lr}
\toprule
Order-eight computation & Count\\
\midrule
Initial matrices before identification & $679$\\
Row-sorted matrices after column permutations & $827\,960$\\
Types up to row and column permutations & $585$\\
Classes after color swap and transposition & $171$\\
Classes retained after one simultaneous round & $1$\\
Classes retained after two simultaneous rounds & $0$\\
\bottomrule
\end{tabular}
\end{center}

The complete enumeration is in \texttt{obstruction8.cpp}. To generate the catalog, read the ternary arrays in row order and keep at least the lexicographically greatest array under row and column permutations. At each step sort the new row in descending order within each consecutive block of columns identical so far. Restrict every future row to have sorted version under those same blocks at most the chosen row. Both conditions hold for a lexicographic maximum. Check weight feasibility and the singleton test while adding rows, then test the full arrays as specified above. This gives 679 arrays before deduplication. Sorting the rows after each of the $7!$ column permutations identifies types. The $827\,960$ matrices count the resulting distinct row-sorted patterns across all types. Thus the empty last round proves $\Mfam_2(8)$ impossible.

An alternative computation lists row multisets directly, without pruning by column symmetry. For each occupied position it checks for a perfect matching containing that position. This is equivalent to the second catalog test by Hall's theorem applied after fixing the edge. For extensions it assigns rows of $Z$ and checks the columns at completion. The programs agree on the row-sorted patterns, both partitions of the catalog, and the two elimination counts.

\section{The exclusion at order nine}\label{sec:nine}

At order nine it is useful to study the transitions between \emph{all} pairs of parallel lines as a pair of graphs. First we bound how often the same subspaces can occur. We then state the finite information needed and give the graph argument. The computation establishing this information follows in Section~\ref{s:search}.

\begin{theorem}\label{t:nine}
At order nine there is no orthogonal pair in which both squares have maximal cardinality.
\end{theorem}

Assume for contradiction that there is a pair at order nine. Refer to the two squares $X,Y$ as colors and their entries at a cell $s$ as $x_s,y_s$. Each of the 18 grid lines is a basis in each color. Compare the bases of two parallel lines $E,A$, initially two rows. In the first color form the binary matrix
\[
           P_{ij}=[\ip{x_{A_i}}{x_{E_j}}\ne0].
\]
Form $Q$ in the second color. We may order the cells of each row independently. The grid columns give a perfect matching of common zeros of $P,Q$. Product orthogonality also gives $P_{ij}Q_{ij}=0$ at every position. Each support is that of a unitary matrix. Every row and column has weight at least two by distinctness of the rays, hence at most six.

A \emph{block} of a support means a connected component of its bipartite graph. Each block gives a common coordinate subspace of the two bases. Indeed, the vectors on either side are orthogonal to the complementary set on the other side, so their two spans agree. The size of a block is the number of vertices on either side. A block of size two is full. A block of size three is full or has just one zero. Two zeros would have to be in different rows and columns, giving a singleton intersection of two rows, impossible by unitarity.

\subsection{Common subspaces}\label{s:dimensions}

Say a row \emph{uses} a $d$-space $W$ in one color if $d$ of its vectors form a basis of $W$. We work in color $X$ without loss of generality.

\begin{lemma}\label{l:two}
No three rows use the same two-dimensional subspace.
\end{lemma}
\begin{proof}
Suppose they do. Call the six cells in this subspace anchors and denote their vectors by $x_i,y_i$, $1\le i\le6$. Vectors from different anchor rows in $W$ cannot be orthogonal. Otherwise one repeats the ray of the other's mate in its row. Thus all six columns are distinct, and $y_1,\ldots,y_6$ are orthonormal, using product orthogonality between rows and Latin orthogonality within each row. Write $D$ for their three-dimensional orthogonal complement.

For each $i$ let $w_i$ be the mate of $x_i$ in $W$ in its row. Say a cell $s$ contributes to $i$ if
\[
                     \ip{w_i}{x_s}\ip{y_i}{y_s}\ne0.
\]
No anchor contributes. At a contributing cell the projection of $x_s$ to $W$ is a nonzero multiple of $w_i$, because $x_s$ must be orthogonal to $x_i$. Its norm is strictly less than one by distinctness of rays. Also $y_s$ is orthogonal to every $y_j$ for $j\ne i$, since a nonzero projection cannot be perpendicular to two different anchor rays. No cell in an anchor column contributes. In column $i$ the $Y$ inner product vanishes, and in another anchor column the projection would be perpendicular to two different anchor rays.

Expanding $w_i\otimes y_i$ in the product basis gives
\[
           1=\sum_s |\ip{w_i}{x_s}|^2 |\ip{y_i}{y_s}|^2 .
\]
Each of the three remaining columns contributes strictly less than one. Indeed its second factors sum to one and all contributing first factors are strictly smaller than one. Thus each $i$ needs at least two columns. But in a single column choose one contributing cell for each label $i$ present. Their $y_s$ lie in $\CC y_i\oplus D$. Their projections onto $D$ are nonzero by distinctness of rays and mutually orthogonal by the column condition and the distinct labels. There are at most three such labels. The total number of incidences is at least 12 and at most nine, a contradiction.
\end{proof}

\begin{lemma}\label{l:three}
No four rows use the same three-dimensional subspace.
\end{lemma}
\begin{proof}
Consider the twelve cells of such a subspace. Between any two triples at most one pair is orthogonal in $X$, by the size-three observation in Section~\ref{sec:nine}. At least three pairs of cells from different rows share a column, as there are just nine columns. They are orthogonal in both colors. The graph on these twelve cells joining nonorthogonal $Y$ vectors therefore has at most $\binom42-3=3$ edges. Distinct components span orthogonal subspaces. A component with $k\ge2$ vertices and $e$ edges has rank at least two, so the loss of rank is at most $k-2\le e-1$. If the graph has an edge the total loss is at most $3-1=2$, and otherwise it is zero. This gives rank at least ten in either case, which is impossible.
\end{proof}

Write $T$ for the support type with three blocks of size three.

\begin{lemma}\label{l:K4}
Four rows cannot have all six of their transitions of type $T$ in the same color.
\end{lemma}
\begin{proof}
Fix one of the rows $E$. Each other row partitions the nine labels of $E$ into three triples. Consider two such rows $A,B$ and the partitions they induce. Let $I$ be an $A$-triple which is not a $B$-triple. It cannot meet three $B$-triples. Indeed any member of the $A$-basis on $I$ uses at least two coordinates of $E$. Each nonzero singleton in a different $B$-triple supplies at least two nonzero $B$-coordinates, exceeding three.

Thus $I=L\cup\{e\}$ with $|L|=2$, where $L$ lies in one $B$-triple and $e$ in another. Every $A$-vector using $e$ has a nonzero projection on $\Span L$ and already uses at least two $B$-coordinates from the triple containing $e$. Its projection on $\Span L$ must therefore be a multiple of a single $B$-vector lying in $\Span L$. There is at most one such $B$-ray, since two would give two zeros in the same column of a three-block. All $A$-vectors using $e$ consequently lie in one two-dimensional space. There are exactly two of them. The third lies in $\Span L$ and is perpendicular to the indicated $B$-ray.

In particular $e$ is determined by $A,I$ alone, as the unique column of weight two in the block. The $B$-ray in $\Span L$ is also determined by $A,I$, as the ray perpendicular there to the third vector. If two other rows both change this same triple of $A$, they repeat a ray.

If all three partitions agree, Lemma~\ref{l:three} applies to any triple. Otherwise choose a partition different from both others, naming its row $A$. Each other partition changes at least two of the three $A$-triples. They change at least one in common, which is impossible by the preceding argument.
\end{proof}

\subsection{The finite information used}\label{s:classification}

Call a support \emph{small} if it has one of the following forms, up to independent permutations on the two sides.
\begin{itemize}
\item $U$ consists of blocks of sizes $2,2,2,3$.
\item $T$ consists of blocks of sizes $3,3,3$.
\item $V$ consists of two blocks of size two and a block of size five. On five letters $a,b,c,d,e$ the latter has rows
\[
           abcd,\quad abcd,\quad abe,\quad abe,\quad cd.
\]
\end{itemize}
The transpose of the displayed block is equivalent to it. In particular every row and column of a $V$ support has weight at most four. The size list $2,2,5$ alone does not suffice for this designation.

For rows $E,A$, a \emph{small path} in color $X$ is a third row $B$ such that the two transitions $A,B$ and $B,E$ in $X$ are small. A path induces a pair of partitions, one of the $A$-basis and one of the $E$-basis, from those two transitions. We use $H,G$ for connected supports of size nine with roles specified below. These labels depend on the comparison in the other color.

\begin{proposition}[Computer-assisted classification]\label{p:class}
For a pair of distinct rows the two types, in either order, are among
\[
                          UU,\quad TT,\quad TH,\quad VH,\quad UG.
\]
The following conditions hold in either color.
\begin{enumerate}
\item A transition labeled $G$ has no small path with both steps of type $U$.
\item For $H$ a small path is possible only with two $T$ steps. At most one pair of induced endpoint partitions is possible. For the $H$ opposite a $V$ there is no small path at all.
\item A transition $U$ has no small path.
\item Fix a transition $V$ and distinguish either endpoint $E$. On a small path the step at $E$ is of type $V$ or $T$. For the former, all induced partitions at $E$ contain one fixed pair as a part. For the latter, all induced partitions at $E$ contain one fixed triple as a part.
\end{enumerate}
\end{proposition}

The finite verification of Proposition~\ref{p:class} is given in Section~\ref{s:search}. It uses Lemma~\ref{l:two}, which was proved independently of this classification.

\begin{corollary}\label{c:codeg}
In either color, an $H$ transition has at most one small path, and a $V$ transition has at most three.
\end{corollary}
\begin{proof}
Suppose two paths through $B,C$ exist for $H$ between $E,A$. Both have type $TT$ and give identical partitions on each end. Thus $B,C$ both use the same three triple subspaces from $E$. Their transition has these three blocks, each connected since it cannot split into smaller blocks of size at least two. The same applies using $A$. Connected components of the $B,C$ transition are unique. Hence the decompositions from $E,A$ give the very same subspaces, contradicting connectedness of their transition.

For $V$, Lemma~\ref{l:two} permits at most one intermediate row using the fixed pair at $E$. Lemma~\ref{l:three} permits at most two using the fixed triple there.
\end{proof}

\subsection{The two graphs}\label{s:graph}

\begin{proof}[Proof of Theorem~\ref{t:nine} from Proposition~\ref{p:class}]
On the nine rows define two graphs by joining a pair if the transition is small in the corresponding color. Every pair belongs to at least one graph. The degrees therefore satisfy $d_X(v)+d_Y(v)\ge8$ at each vertex. A small path between two vertices is precisely a common neighbor in the graph. The labels of the nonedges are $G,H$.

First, the $U$ edges form a matching in either graph. If two meet, their opposite side of the triangle cannot be small, since a $U$ edge would have a small path. It cannot be $H$ or $G$ either, by the conditions on those types.

Now let $EF$ be a $U$ edge in $X$. For any other $X$ neighbor $R$ of $E$, the pair $FR$ is outside the graph and cannot be $H$, as the path through $E$ uses a $U$. Thus $FR$ is $G$, so it is a $U$ edge in $Y$. By the matching property there is at most one such $R$. Both endpoints have $X$ degree at most two. Neither can be incident to a $U$ edge in $Y$, since that would also give it $Y$ degree at most two. In particular $F$ cannot be incident with an edge $FR$ of type $U$ in $Y$. Hence no such $R$ exists at either end.

It follows that in $Y$ both $E$ and $F$ are adjacent to all seven remaining vertices. Among these seven, every pair has two common $Y$ neighbors, so none can be $H$ there by Corollary~\ref{c:codeg}. The missing $Y$ edges among the seven are $G$ and hence form a matching, being $U$ in $X$. The $Y$ graph on the seven contains a clique of four, by omitting one endpoint of each missing edge. Every edge in this clique has at least four common $Y$ neighbors, two within the clique and $E,F$ outside it. Thus each is $T$, contradicting Lemma~\ref{l:K4}. This eliminates $U$ and $G$ entirely.

Suppose next that $EF$ is $V$ in $X$. It is $H$ with no small path in $Y$. Thus every other vertex must be adjacent in $X$ to at least one of $E,F$. Adjacency to just one would give an $H$ in $X$ with a small path containing a $V$. Consequently all seven are common neighbors in $X$, contrary to Corollary~\ref{c:codeg}.

Only $TT$ and $TH$ remain. In either graph a nonedge has at most one common neighbor. The same holds for an edge. Otherwise two common neighbors would have to be adjacent themselves, giving a four-clique of type $T$. Counting common neighbors in the two graphs gives
\[
  72 = 2\binom92
      \ \ge\ \sum_{v=1}^9\left(\binom{d_X(v)}2+\binom{d_Y(v)}2\right)
      \ \ge\ 9\cdot2\binom42 =108,
\]
a contradiction.
\end{proof}

\section{The finite computation at order nine}\label{s:search}

\subsection{Catalog of parallel supports}

We detail the finite computations proving Proposition~\ref{p:class}. The inputs are binary supports. All choices of complex entries with such supports must pass the tests, regardless of possible cancellations when there are two or more summands.

\subsubsection*{Single-support tests}

Rows of a unitary support never meet in a singleton, and the same holds for columns. For a subset $S$ of rows let $J$ be the set of columns touched and $K$ the columns hit at least twice.
\begin{enumerate}
\item $|J|\ge |S|$. In equality no row outside $S$ meets $J$, since the selected rows span all its coordinates.
\item The rows of $S$ touching $K$, restricted to $K$, are nonzero and mutually orthogonal, since every common coordinate belongs to $K$. Their number is at most $|K|$. In equality they form a basis after normalization. Thus no two columns in $K$ can meet in exactly one of these rows, since the rescaled submatrix is unitary.
\end{enumerate}
Use these tests and their transposes. It suffices to check proper subsets. For the second test subsets of size less than three need no further checks after the singleton tests. For supports of intersecting lines used below a known entry of weight one is allowed at the intersection. The subset assertions still hold.

\subsubsection*{Enumeration and symmetry}

For two parallel rows $E,A$, list pairs $P,Q$ as in Section~\ref{sec:nine} with these single-support tests. Identify row and column permutations applied to the two matrices together, simultaneous transposition and interchange of colors. This is valid because the matching of grid positions is sought later. A description of the enumeration in \texttt{order9.cpp} follows.

\begin{enumerate}
\item Put the lighter support first, so its weight is at most $9\cdot8/2=36$. List its rows in nondecreasing weight order, each of weight two through six. For each fixed weight order we may maximize the row strings lexicographically under column permutations and allowed row permutations. Within columns still identical on the prefix, sort the new row with ones first. A future row of the same weight, similarly sorted using the groups \emph{before} this step, cannot exceed the new row. Otherwise choosing it now would improve the string. These rules retain a representative. Check singleton intersections, the total weight budget and that each column can still reach weight two. Check the transposed weights and singleton tests and then the subset tests.
\item Canonicalize a binary support up to row and column permutations. At each step choose the largest next row after sorting within tied column groups. Branch over all rows attaining it, ignoring identical duplicates. Each branch refines the groups and fixes that row. Keep the largest complete string. For a pair of matrices use the same procedure with the $P$ mask first and the $Q$ mask second in the comparison at each row. Within a group place $P$ first, $Q$ second and common zeros last. All permutations preserving earlier rows are available within the tied groups, so this procedure really does compute a canonical form.
\item For $P$ take the lesser of the binary forms of $P$ and its transpose and discard duplicates. For speed reorder the rows by decreasing weight with equal strings contiguous. List rows of $Q$ disjoint from $P$ with weight at least two and leaving a common zero. Require total weight at least that of $P$. Sort within equal $P$ rows and within tied columns that are identical in $P$ and in the $Q$ prefix. These simultaneous restrictions hold at a lexicographic maximum under the corresponding permutations. A pair of columns that has met once in $Q$ must have room to meet again in a later row outside $P$. Require at least $t$ distinct common-zero columns in the first $t$ rows.
\item Apply the remaining single-support tests to $Q$ and find a perfect matching of common zeros by exhaustive assignment. When weights tie, the minimum binary form across transposition and color choices must be that chosen for $P$. Of the orientations giving this same first binary form retain the least canonical pair under a fixed order. Deduplicate. No completeness argument depends on removing all duplicates.
\end{enumerate}

The first pass gives $12\,676\,019$ row strings, $57\,909$ after the transposed simple tests and $21\,093$ after the subset tests. This gives $3\,858$ first supports. The total catalog contains $1\,078\,227$ pairs. The implementation uses two separate ordering conventions. During generation the first column is the low bit of each mask. Canonicalization places the first tied group in the high bits. These separate maximizations need not pick the same representative.

\subsubsection*{A class handled before testing the other lines}

We can test cheaply whether a connected support could arise through two $U$ steps. In coordinates of the intermediate basis, fix the first $U$ support, once for each possible three-block. On the other side choose the three coordinates for the triple, its possible missing letter in one row (or none), and any partition into pairs of the six remaining coordinates. Orders of rows at either endpoint do not matter.

For a pair of endpoint vectors, disjoint supports force a zero inner product and a singleton intersection forces a nonzero inner product. Enumerate both possibilities at all remaining positions. Apply the single-support, weight and connectivity tests and take the canonical binary forms. The implementation sorts the rows of the two masks of forced and possible nonzeros and, between equal such rows, orders the choices of the final support. If the possible support is disconnected, its subgraphs cannot give a connected support. The $241$ distinct mask templates give $49$ connected support forms. The list contains every connected transition through two $U$ steps that could occur in an orthogonal maximal pair, in particular with all weights at most six.

When one matrix has type $U$ and the other is connected and outside that list, label the latter $G$. Set all $179\,767$ such pairs aside. They are \emph{retained} throughout the proof and can serve as column transitions in later tests. This establishes part 1 of Proposition~\ref{p:class}. The remaining $898\,460$ cases are the initial input for the next step. These include $U$ with a connected partner inside the list of 49 forms. All such comparisons must be eliminated.

\subsection{Crossing columns}\label{s:four}

\subsubsection*{A single crossing column}

For a common zero $(i,j)$, try the column $B$ containing $E_j,A_i$. Every other member $b$ of $B$ has a word of four binary masks, its supports
\[
                        (x,y,a,b') \quad\text{in}\quad
                    (E_X,E_Y,A_X,A_Y).
\]
Here subscripts indicate colors. The first two masks are disjoint and avoid $j$, the last two are disjoint and avoid $i$. They all have weights two through six. The two fixed members have known words, with the appropriate singleton in their own basis. The following tests are used by \texttt{Transform} and \texttt{Solver}.

\paragraph{One member.}
For a triangle of unit vectors expand an inner product through an orthonormal basis. If the corresponding supports have empty intersection, the result must vanish. With exactly one term it must be nonzero. We use both directions, for example to test $(x,a)$ by expanding through $E_X$ and through $A_X$. Explicitly, with $p_u$ denoting row $u$ of $P$,
\[
   \{u: |p_u\cap x|=1\}\ \subseteq\ a\
         \subseteq\ \{u:p_u\cap x\ne\varnothing\}.
\]
Apply the same test to $P^\top$ with $a,x$ exchanged. A further rule concerns a triangle in which two of the three expansions reduce to one term at the same three vectors. If the three absolute inner products are $\alpha,\beta,\gamma$, the two equalities $\alpha=\beta\gamma$ and $\beta=\alpha\gamma$ with positive factors force $\gamma=1$. Reject this when the two vectors defining $\gamma$ are in different cells. Known coincident endpoints are exempt. Repeat in $Y$ with $Q$.

\paragraph{Several members.}
List seven words, allowing repetitions. For two of them forbid singleton intersections in any of the four masks by orthogonality in $B$. For a block of $P$, the inner product of the projections on its common subspace can be computed in either of its coordinate sets. Thus an empty intersection within the block on one side and a singleton on the other are forbidden. Apply this also to $Q$.

For a subset of $d$ chosen nonendpoint members of $B$ in the $X$ color let $J$ and $I$ be the unions of their $E$ and $A$ masks. If $L$ is the actual unitary with support $P$ taking $E$ coordinates to $A$ coordinates, then
\[
                        \operatorname{rank} L_{I^c,J}\le |J|-d .
\]
Indeed, $d$ independent vectors on $J$ map to zero outside $I$. To bound this rank below, choose a row with fewest positive remaining hits, record one hit, delete all columns hit by that row, and repeat. The recorded entries give a triangular minor with nonzero diagonal. A rank bound of one also forces all nonzero rows of the submatrix to have identical supports. Test both directions in both colors, and apply the subset dimension tests whenever useful.

\paragraph{Completion and pruning.}
Including the two fixed words gives four transition supports from $B$ to the two original rows. Use the single-support tests. In each support all coordinates must appear, at least twice except for the known intersection coordinate. Any pair of coordinates appearing together must occur together at least twice. For every $A_u,E_v$ also expand through $B$. A nonzero entry of $P$ or $Q$ requires at least one term. A zero entry permits zero or at least two terms. If a nonendpoint $b$ would be the sole term for $\gamma=|\ip{x_{A_u}}{x_{E_v}}|$, put $\alpha=|\ip{x_b}{x_{A_u}}|$ and $\beta=|\ip{x_b}{x_{E_v}}|$. Then $\gamma=\alpha\beta$. If also $\alpha=\beta\gamma$ or $\beta=\alpha\gamma$ by a one-term expansion, one of $\alpha,\beta$ is one, repeating a ray. In such a case a second term is required. The same applies in $Y$.

The program stores these requirements using sets of features, with flags for seen once, seen at least twice and requiring a second occurrence by the triangle rule. A required feature must still have a compatible word supplying it. Choose a missing requirement, breaking ties in the feature order by index. For \emph{each} available word covering it, try a branch in which that word is the least covering word used by the remaining multiset. Remove incompatible words and only those earlier words covering that same requirement. Leave the selected word available for repetitions when compatible with itself. When no requirement remains, try each possible least word of the remaining multiset. This tries every feasible multiset, since the seven positions have no prescribed order. In the next part tests on a different column likewise use only the existence of a matching to these positions.

Delete a common zero when the column is impossible, also deleting copies from identical rows or columns of the original paired support. Such copies are equivalent under a permutation preserving $P,Q$. Discard the pair if available common zeros lose their perfect matching.

\subsubsection*{Two crossing columns}

Suppose the first test has retained a family of supports. It applies equally to parallel columns by transposing the entire grid. This permits a stronger test with a second column $B'$ through $E_k,A_l$, where $k\ne j$ and $l\ne i$. Figure~\ref{fig:crossing} shows the two proposed matches.

\paragraph{Signatures.}
View a pair of disjoint supports as a matrix with letters $0,X,Y$. For ordered rows $r,s$ and distinct matched zero columns $c,d$, record the nine counts
\[
             \#\{u:(M_{ru},M_{su})=(\alpha,\beta)\}
                   \qquad(\alpha,\beta\in\{0,X,Y\})
\]
and the two letters $M_{rd},M_{sc}$. Record also the signature of the rows $c,d$ of the transpose with marked columns $r,s$. Require the two marked zeros to extend to a perfect matching of common zeros. Make a list of individual signatures and of ordered pairs of signatures obtained together. Include both color orders and both orientations for every surviving pair, including all $UG$ pairs. These records are invariant under reordering the unmarked positions. Each count is at most six, since each of $X$ and $Y$ occurs at least twice and at most six times. Three bits per count and four bits for the cross letters suffice. For a partially assigned line, subtract the contributions of the two marked positions and store all coordinatewise smaller histograms with the same cross letters.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=-1cm,font=\small]
\node[font=\small\bfseries,ink] at (2.65,-.95) {Three rows of the grid};
\foreach \x/\nm in {1.5/B,3.8/B'}{
  \node[ink] at (\x,-.35) {$\nm$};
  \fill[accent!10] (\x-.50,0) rectangle (\x+.50,3.15);
}
\foreach \y/\rowname/\a/\b in {.34/E/E_j/E_k,1.04/A/A_i/A_l,2.38/R/v/w}{
  \node[ink] at (-.32,\y) {$\rowname$};
  \draw[ink!60] (0,\y-.34) rectangle (5.3,\y+.34);
  \foreach \x/\letter in {1.5/\a,3.8/\b}{
    \fill[accent] (\x-.50,\y-.34) rectangle (\x+.50,\y+.34);
    \node[white] at (\x,\y) {$\letter$};
  }
}
\draw[accent,dashed,thick] (2,2.38)--(3.3,2.38);
\node at (2.65,1.96) {$\vdots$};
\node at (2.65,3.00) {$\vdots$};
\begin{scope}[xshift=7cm]
\node[font=\small\bfseries,ink] at (2.55,-.95) {Comparison of $A$ with $E$};
\node[ink] at (1.7,-.35) {$j$};
\node[ink] at (3.4,-.35) {$k$};
\node[ink] at (-.32,.48) {$i$};
\node[ink] at (-.32,1.44) {$l$};
\fill[accent] (.95,0) rectangle (2.45,.96);
\fill[accent] (2.65,.96) rectangle (4.15,1.92);
\draw[ink!60] (0,0) rectangle (5.1,1.92) (0,.96)--(5.1,.96);
\node[white] at (1.7,.48) {$0$};
\node[white] at (3.4,1.44) {$0$};
\node at (1.7,1.44) {$M_{lj}$};
\node at (3.4,.48) {$M_{ik}$};
\foreach \x in {.45,4.65} \foreach \y in {.48,1.44}
   \node[ink!70] at (\x,\y) {$\cdots$};
\node[text width=5.05cm,align=center,font=\footnotesize] at (2.55,2.72)
 {The two zeros mark $B$ and $B'$.\\ Cross letters lie in $\{0,X,Y\}$.};
\end{scope}
\end{tikzpicture}
\caption{A proposed second crossing column. The indices on $E$ and $A$ are local to those bases. The common-zero matching tells which entries lie in the same grid column. The row pairing of the seven extra members, such as $v$ and $w$, is still to be determined.}\label{fig:crossing}
\end{figure}

\paragraph{Testing the columns.}
For each possible second match $(l,k)$ perform the following necessary checks.
\begin{enumerate}
\item From the words already assigned in $B$, read the two support rows of $E_k,A_l$ against $B$. In the parallel comparison $B',B$, they must give a listed signature with the cells $E_j,A_i$ marked. This applies also to partial histograms while building $B$.
\item Build $B'$ by the single-column test. For each of its additional words $w$ try every possible partner $v$ in $B$ in the same grid row $R$. These two cells are orthogonal in both colors. Use the same singleton and block projection tests as for two members of a column. Their supports in $E$ must give a listed signature of $R,E$ with $j,k$ marked. Their supports in $A$ must do likewise with $i,l$ marked.
\item For $w$ enumerate possible supports against $B$ itself. In each color intersect the two lists given by the single-member tests through $E$ and through $A$. Require the two masks to be disjoint, with a common zero at the proposed partner $v$. Paired with each of $E_k,A_l$ in turn, this row against $B$ must give a listed signature with the corresponding marked cells. Keep all possible partner labels. These masks need not be made consistent across different $w$, a relaxation.
\item At the end require a matching of the seven extra cells of $B'$ to the seven in $B$ using the partner labels. Also read the two support rows of $E_j,A_i$ against $B'$ and require that this signature and the one in step 1 appear together in the list of paired signatures. The partial-histogram test on $B'$ can be used throughout, with $(i,j)$ required as a match.
\end{enumerate}

Whenever a partial histogram test is made, require the possible matches on the remaining positions to admit a perfect matching. During a test of the second column, force the original match $(i,j)$ in this check. Any actual ordering of the grid supplies such a matching.

For a completed first column $B$, the retained possibilities for $(l,k)$ must contain a perfect matching of the eight remaining positions of $A$ and $E$. Each second column can be tested independently. Failure of this requirement rejects this completion of $B$. For a given first match all possible completions have to fail before the match is deleted. Identical-row or identical-column symmetry remains valid since the existence of the initial matching is invariant under those permutations.

\paragraph{Limits and bookkeeping.}
All positive tests are used as necessary conditions only. The finite work limits in the implementation are conservative. Exhausting any local budget retains that possibility. A case deferred altogether is included both when forming the next list of signatures and in the final analysis if still present. A rejected case always lacks a matching after complete failures of individual tests. To see the validity of iteration, suppose a pair of squares exists. At the start every one of its parallel comparisons occurs up to symmetry. Every signature it needs is then available. Its actual columns and matchings pass all tests, so all of its comparisons are retained at the next step as well. This argument also permits using information from deletions earlier in a single test of a fixed pair.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Pass & First nodes & Stops & Second nodes & First completions & Retained\\
\midrule
Initial & -- & -- & -- & -- & $898\,460$\\
One column & 450 & 2 & -- & -- & $14\,962$\\
One column & 1500 & 5 & -- & -- & $1187$\\
One column & 6500 & 9 & -- & -- & $432$\\
Two columns & 9000 & 3 & 200 & 30 & $266$\\
Two columns & $32\,000$ & 6 & 1000 & 120 & $242$\\
\bottomrule
\end{tabular}
\caption{A run of the support reduction. The counts omit the reserved $UG$ cases throughout. Work limits apply per first match or per second match, as appropriate. The stops column limits how many inconclusive first matches are needed before retaining a comparison.}\label{tab:run}
\end{table}

Table~\ref{tab:run} reports the computation. Its finite conclusion is the following.

\begin{proposition}[Output of the support reduction]\label{p:run}
From the $898\,460$ comparisons outside the reserved class, the crossing-column tests leave a list of $242$ comparisons. In particular every parallel comparison in a hypothetical solution is equivalent either to a reserved pair or to a member of this list.
\end{proposition}

The complete enumeration and reductions are implemented in \texttt{order9.cpp}. The program can leave $TT,UU,TH$ and $VH$ for the final test as soon as the single-column rounds finish, since the argument below checks the extra conditions on $V,H$. A different ordering in the enumeration may change the intermediate counts. The program reports failure if any other type remains after all rounds. In the reported run, the residual cases, including all those deferred in this way, have the following types.
\[
\begin{array}{c|rrrr}
      &UU&TT&TH&VH\\\hline
   \text{Retained}&68&86&66&22
\end{array}
\]

\subsubsection*{Rechecking the discarded comparisons}

For each pass we store a list in the order of its input comparisons. An empty record means that the comparison is retained. For a discarded comparison the record gives just the common zeros whose tests failed, in the order of deletion. A position has code $9i+j$, with indices starting at zero. The record contains neither a proof of failure nor information about the search tree.

The separate program \texttt{columns.cpp} starts from a second computation of the reserved class. At each indicated position it constructs the domain of four-mask words anew. It uses the same necessary conditions, with a different traversal. For the least supplier chosen in a branch it fixes the \emph{entire multiplicity} before moving on. This multiplicity is bounded by the smallest of the four mask sizes, since orthogonal vectors with the same support are independent in that coordinate subspace. At a complete assignment it tests the rank bounds for every subset of at least two nonendpoints. In the last two passes it reconstructs the signature sets from all cases still present at the start of the pass, including the reserved class. A secondary search that reaches its limit returns a possible extension. A first-column search that finds a possible extension or reaches its limit fails to verify the proposed deletion.

After deleting a position and all its copies under permutations of identical rows and columns, the checker proceeds with the diminished graph of possible matches for that comparison. For a discard it ultimately requires a set of rows with fewer common-zero neighbors than rows, by direct enumeration of subsets. In the five successive passes it checks $974\,204$, $17\,521$, $912$, $229$ and $35$ indicated deletions. The $898\,218$ discards and the remaining list of 242 comparisons agree with Proposition~\ref{p:run}.

\subsection{Small paths and partitions}\label{s:partition}

The file \texttt{profiles.py} checks the remaining assertions of Proposition~\ref{p:class}. It first checks the number and distinctness of the cases, the weights, singleton and subset conditions in both orientations, component balance, disjoint colors, the common-zero matching and the identity of the archived list. It checks the forms of the residual supports, including the precise five-block of $V$.

\subsubsection*{The tests}

Let $P$ denote the support between $A$ and $E$ in one color. Its row $P_i$ is identified with a set of column labels. For a proposed intermediate row $B$ on a small path, let $\mathcal R,\mathcal C$ be the partitions of the labels of $A,E$ induced by their transitions to $B$. Use the following necessary conditions.
\begin{enumerate}
\item Neither partition contains a pair already a two-block of $P$ on the corresponding side. Otherwise three rows use the same plane, contrary to Lemma~\ref{l:two}.
\item For $i,i'$ in different parts of $\mathcal R$ and $J\in\mathcal C$, the number $|P_i\cap P_{i'}\cap J|$ cannot be one. Indeed the projections of these two $A$-vectors onto the span of $E_J$ are orthogonal, since in $B$ they have disjoint support and that subspace is a coordinate subspace of $B$. Use the transposed rule as well.
\item In a rectangle $I\times J$ of $\mathcal R\times\mathcal C$ containing a nonzero of $P$ at least two rows and at least two columns are nonzero. The two subspaces are spanned by subsets of $B$, which must intersect if the rectangle is nonempty. A common $B$-vector uses at least two coordinates on each side. Each corresponding $A$-vector projects nontrivially onto the $E$ subspace, and conversely.
\item For a pair $\{i,i'\}$ in $\mathcal R$, each of the two corresponding $B$-vectors has nonzero coordinates on both $A$ entries. Its $E$ support contains the symmetric difference $P_i\mathbin{\triangle}P_{i'}$. This difference has size at most the maximum row weight of the step from $B$ to $E$, which is three for $U,T$ and four for $V$. Use the transposed rule too.
\end{enumerate}

List all partitions of the labels $0,\ldots,8$ of each shape by taking successive subsets of the prescribed sizes from the unused letters. For equal sizes choose increasing bit masks to remove repetitions. There are $1260,280,378$ partitions for $U,T,V$, respectively. For each ordered pair test the conditions above. In the program a bit set holds possible partitions on the other side. Step 2 intersects this set with the precomputed set of partitions keeping a specified pair together. Steps 1 and 4 also act on one partition at a time. Then apply step 3 to every remaining pair.

\subsubsection*{Results}

For either form of $U$ (full triple or one missing entry) there are no partition pairs. Among the $TH$ cases, 52 of the $H$ supports allow none and 14 allow exactly one, each of type $TT$. Each of the $VH$ cases gives none on its $H$ side. These counts refer to occurrences in the retained list, allowing repetitions of the same single-color support.

To make the last check explicit, encode subsets by the integer $\sum_{i\in S}2^i$. Use the following row masks for $V$.
\[
              (480,480,400,400,96,12,12,3,3).
\]
The only successful pairs of shapes $(\mathcal R,\mathcal C)$ are $VV,VT,TV$, with counts $8,4,4$, respectively. For the indicated endpoint the common part over all successful pairs of a given last shape is shown below.
\[
\begin{array}{c|rr}
  \text{Endpoint labels}&\text{Step }V&\text{Step }T\\\hline
  \text{Columns of the displayed matrix} &384&400\\
  \text{Rows of the displayed matrix} &3&19
\end{array}
\]
The first column of answers gives pairs, and the second gives triples. These conclusions are preserved under all permutations of the labels. This proves part 4 and completes the verification of Proposition~\ref{p:class}, hence of Theorem~\ref{t:nine}. Together with Section~\ref{sec:obstruction}, this completes Theorem~\ref{t:pairs}.

\FloatBarrier
\section{Consequences and remaining problems}\label{sec:conclude}

Theorem~\ref{t:main} shows that requiring every local state to be different is compatible with a growing number of pairwise orthogonal squares in \emph{every} sufficiently large dimension. On prime-power cubes $n=q^3$ with $q\ge3$, $q\ne5$, Proposition~\ref{p:cube} gives $\lfloor(q+1)/2\rfloor$ squares, the maximum in its specified model. There is a large gap between the uniform power bound, the order $n^{1/3}$ attained on these cubes and the sublinear upper bound of Theorem~\ref{t:upper-rank}. One way to improve the uniform estimate would be to construct more possible hole sizes at a given ordinary order, reducing the size of the master needed to realize a remainder.

Let $n_{\min}$ be the least nontrivial order admitting a maximal pair, and let $n_{\rm all}$ be the least integer from which on every order admits such a pair. Our results give
\[
           10\le n_{\min}\le27,\qquad
           n_{\min}\le n_{\rm all}\le1239 .
\]
An exact value for either parameter remains to be determined. By Theorem~\ref{t:cycle-min}, reaching a smaller order than 27 requires leaving the three-factor model in both squares. At orders 10 and 11 the restriction in Appendix~\ref{app:regular} excludes constructions with a common regular action on rows. Removing the symmetry hypothesis would require new information about interactions between bases. The order-nine argument suggests studying how often several lines can use the same subspace, even when the supports of individual transitions are feasible.

\appendix
\section{A restriction at orders nine through eleven}\label{app:regular}

The exclusions through order nine use no symmetry assumption. The following further exclusion concerns a common regular action on rows with columns fixed. For example, in a construction by normalized character restrictions with a common subgroup of row characters, translating a row index acts by a fixed diagonal unitary in each square.

\begin{proposition}
For $n\in\{9,10,11\}$ no pair witnessing $\Mfam_2(n)$ has the following property. There is a group $G$ of order $n$ indexing the rows such that simultaneous left translation of the two row indices preserves whether the entries of two cells are orthogonal, in each square separately.
\end{proposition}
\begin{proof}
For distinct grid columns $i,j$ and one square, write $S_{ij}\subset G$ for the set such that the entries at $(g,i)$ and $(h,j)$ are nonorthogonal precisely when $g^{-1}h\in S_{ij}$. Thus $S_{ji}=S_{ij}^{-1}$, the two sets for the two squares are disjoint, and each set avoids the identity and has size between $2$ and $n-3$. Use $S_{ii}=\{1\}$ with $1$ the group identity.

For three columns $i,j,k$, put $a=S_{ij}$, $b=S_{ik}$ and $c=S_{jk}$. Define $T(a,b,c)$ by requiring that for $z\in G$ the number
\[
              \#\{(x,y)\in a\times b:x^{-1}y=z\}
\]
is nonzero if $z\in c$ and differs from one if $z\notin c$. This follows from~\eqref{eq:overlap} in column $i$, since for fixed row indices $g,h$ in columns $j,k$, the intermediate index $u$ gives $x=u^{-1}g$, $y=u^{-1}h$ and $z=g^{-1}h$. Require also $T(a^{-1},c,b)$ and $T(b^{-1},c^{-1},a)$.

The program \texttt{regular.cpp} first lists the sets $a$ satisfying the size and identity conditions and $T(a,a,\{1\})$, $T(a^{-1},a^{-1},\{1\})$. A label is an ordered pair of disjoint listed sets. Fix one column $i$ and use the labels for $(i,j)$, $j\ne i$. Two labels are allowed together only if there exists a third label on $(j,k)$ meeting the three $T$ tests in both squares. For each square the incidence matrix of the $n-1$ sets against $G\setminus\{1\}$ is also a reduced support of two intersecting grid lines. Indeed, compare column $i$ with the row indexed by the identity and invert the indices in column $i$. Thus the row and column weights lie in $[2,n-3]$ and singleton intersections of two rows or two columns are forbidden.

For orders 9 and 10 enumerate nondecreasing lists of $n-1$ pairwise compatible labels, allowing a repeat exactly when the label is compatible with itself. The order of the other grid columns is arbitrary. Apply the incidence tests, pruning as soon as the remaining places cannot meet a weight bound. An order-nine group is abelian. At order ten the normal subgroup of order five is acted on by an involution, either trivially or by inversion. This gives the following list, with $D_{10}$ denoting the symmetry group of a pentagon.
\[
\begin{array}{c|rrrr}
G&\ZZ_9&\ZZ_3^2&\ZZ_{10}&D_{10}\\
\hline
\text{Labels}&6&24&204&1532\\
\text{Surviving lists}&0&0&0&0
\end{array}
\]

For order ten an alternative enumeration counts all compatible length-nine multisets before applying the incidence test. There are 18 in the cyclic group and $4\,027\,730$ in the dihedral group. None covers every nonidentity element even once in both colors.

At order eleven we can give a direct proof. Work in $\FF_{11}$ with a label $(A,B)$. For either set $D$ every nonzero difference has multiplicity zero or at least two by row orthogonality. We first show $|D|\ge5$. If there is a three-term progression, normalize it affinely to $0,1,2$. With at most four points, repeating difference 2 requires a fourth point in $\{-2,-1,3,4\}$, and then difference 3 occurs only once. In the absence of a progression, two pairs repeating a nonzero difference have disjoint endpoints. With at most four points we can normalize to $\{0,1,t,t+1\}$. The differences up to sign are $1,t,t+1,t-1$ with multiplicities $2,2,1,1$ before coincidences. If $t+1=\pm1$ or $t+1=\pm t$, either points coincide or $t=-2,-1/2$. These last values give progressions $(-2,-1,0)$ and $(0,1/2,1)$, respectively. Repetition would therefore require $t+1=\pm(t-1)$, impossible for four distinct points.

Thus both sets have size five. If a difference $d\ne0$ were absent, the cyclic gaps in units of $d$ would be $2,2,2,2,3$ in some order. Then $3d$ would occur just once. Hence all ten nonzero differences occur exactly twice by counting. Since $B$ is the complement of $A\cup\{0\}$, for $d\ne0$ we have
\[
  2=|B\cap(B+d)|=11-12+2+\one_A(d)+\one_A(-d).
\]
Thus $A$ takes one from each opposite pair and $\sum_{a\in A}a^2=0$. Consequently
\[
  -2\Big(\sum_{a\in A}a\Big)^2
    =\sum_{a,b\in A}(a-b)^2=2\sum_{d\ne0}d^2=0 .
\]
The nonzero squares $S=\{1,3,4,5,9\}$ likewise sum to zero and take one from each opposite pair. Choose the sign of $A$ to differ from $S$ in at most two choices. Changing one or two signs in $S$ cannot preserve its sum. Thus the label is $S,-S$ in one order.

In the color with support $h-g\in S$, let $P_s$ be the sum of the arguments of the eleven entries in positions $(g,g+s)$, modulo $2\pi$. For $d\in S$, rows $g,g+d$ share exactly two positions with offsets $(4d,3d)$ and $(5d,4d)$ in the two rows. Indeed $dS=S$. The two terms in row orthogonality must be opposite. Summing their phase differences over $g$ gives
\[
                   2P_{4d}-P_{3d}-P_{5d}\equiv11\pi\pmod{2\pi}.
\]
Each of $4,3,5$ permutes $S$ by multiplication. Summing over $d\in S$ gives $0\equiv55\pi\pmod{2\pi}$, a contradiction.
\end{proof}

\section{The exact minimum for the three-factor formula}\label{sec:cycle-min}

The example at order 27 uses the vectors in~\eqref{eq:cycle} in both squares. We now allow any placement of those rays in one square and impose no construction on its partner. Even the zero pattern alone gives a sharp bound.

For $n_0,n_1,n_2\ge2$ put $N=n_0n_1n_2$ and read subscripts modulo three. For every word $h=((h_{j,0},h_{j,1}))_{j=0}^2$, with $h_{j,b}\in\ZZ_{n_j}$, let
\[
 \xi_h(t)=N^{-1/2}\ph\left(\sum_{j=0}^2
       \frac{t_j h_{j,[t_{j+1}\ne0]}}{n_j}\right),
 \qquad t\in\prod_{j=0}^2\ZZ_{n_j}.
\]
The two ratios used in Proposition~\ref{p:cycle} recover the word. Call a square of order $N$ a \emph{three-factor square} here if in some orthonormal coordinates it uses these $N^2$ rays once each. No conditions are imposed on the letters of the words along lines.

\begin{theorem}\label{t:cycle-min}
Suppose the cells of an orthogonal pair $X,Y$ of quantum Latin
squares of order $N$ can be labeled bijectively by the words so that
\begin{equation}\label{eq:cycle-min-support}
     \ip{X_h}{X_{h'}}=0\quad\Longrightarrow\quad
     \ip{\xi_h}{\xi_{h'}}=0 .
\end{equation}
If one factor is $2$, both other factors are at least $4$.
In particular, among all choices of the factors, the least order of an orthogonal pair with at least one three-factor
square is $27$, even allowing repeated rays in the partner. The bound
is attained with both squares maximal.
\end{theorem}

\begin{proof}
For two words put $a_j=n_j[h_{j,1}=h'_{j,1}]$ and
$d_j=n_j[h_{j,0}=h'_{j,0}]$. The character sums give
\begin{equation}\label{eq:cycle-min-sum}
 F(h,h'):=N\ip{\xi_h}{\xi_{h'}}
   = a_0a_1a_2+\sum_{j=0}^2(d_j-a_j)a_{j-1}.
\end{equation}
Indeed, write $\chi_{j,b}(x)=\ph(x(h'_{j,b}-h_{j,b})/n_j)$.
In the sum for $F$, each summand is the product over $j$ of
\[
       \chi_{j,1}(t_j)+[t_{j+1}=0]\big(\chi_{j,0}(t_j)-\chi_{j,1}(t_j)\big).
\]
Each correction requires zero in the next coordinate, which makes the
next correction vanish. Thus no two corrections contribute together.
The base term sums to $a_0a_1a_2$ and the single correction at $j$ to
$(d_j-a_j)a_{j-1}$.

On every grid line both the $X$ and the $Y$
vectors form orthonormal bases of $\CC^N$. By~\eqref{eq:cycle-min-support},
distinct cells on a line have $F=0$. For any two distinct cells with
$F\ne0$, their $X$ vectors have nonzero inner product. Orthogonality of
the products $X_h\otimes Y_h$ then forces their $Y$ vectors to be orthogonal.

Suppose a factor is $2$ and another is at most $3$. By cyclic rotation
write the factors as $(2,m,k)$, taking $m=2$ if two factors are binary.
Write the words as $(p,r;q,s;u,v)$ with $p,r$ bits. Set
\[
 b=[q=q'],\quad B=[s=s'],\quad c=[u=u'],\quad C=[v=v'],
 \quad e=(-1)^{p-p'},\quad f=(-1)^{r-r'}.
\]
Substitution in~\eqref{eq:cycle-min-sum} gives
\begin{equation}\label{eq:cycle-min-binary}
       F=m(1+f)(b-B)+mkB(c+fC)+kC(e-f).
\end{equation}

\par\smallskip\noindent\textit{Three binary factors.}
For $m=k=2$, write the word difference as $(p,r;q,s;u,v)\in\FF_2^6$.
By~\eqref{eq:cycle-min-binary}, $F/4$ is an integer whose reduction modulo two is
\[
       Q=(1+r)(s+q)+(1+s)(u+v)+(1+v)(r+p).
\]
For distinct words $|F|<8$ by distinctness of the model rays, so $F=0$
exactly when $Q=0$. The polar form $\beta(x,y)=Q(x+y)-Q(x)-Q(y)$
is nondegenerate. Pairing with the coordinate vectors for $p,q,u$
first forces $v,r,s$ to vanish in the radical, and pairing with the
remaining three forces $q,u,p$ to vanish.

Translate labels to put a chosen cell at zero. Its row and column each
span a totally isotropic space for $\beta$, since $Q$ vanishes on the
labels and their pairwise sums. Each span has dimension at most three
and contains eight labels, so the two lines are complementary
three-spaces $A,B$ meeting only at zero. The pairing between them is
nondegenerate. In the transition between their $Y$ bases remove the
common vector. A row indexed by $x\in A\setminus\{0\}$ can be nonzero
only at $y\in B\setminus\{0\}$ with $\beta(x,y)=0$.
Two distinct nonzero elements of $A$ induce independent functionals
on $B$ with just one common nonzero kernel element. Thus two rows overlap in at most one
position, hence in none by orthogonality. Seven disjoint nonempty
supports in seven positions are singletons. The two lines therefore
have the same set of $Y$ rays.

Applying this at every cell shows that all lines have the same set of
eight $Y$ rays. The eight cells with the $Y$ ray of the origin have
pairwise orthogonal $X$ entries. Their labels therefore form a third
three-space on which $Q$ vanishes, meeting $A$ and $B$ only at zero.
It is the graph of an isomorphism $T:A\to B$. But $Q(x+Tx)=0$ implies
$\beta(x,Tx)=0$, making $(x,y)\mapsto\beta(x,Ty)$ a nondegenerate
alternating form on a three-space, impossible since alternating forms
have even rank.

\par\smallskip\noindent\textit{Two bases from opposite bits.}
We now have $k\ge3$. For fixed $r,s,u$,
\eqref{eq:cycle-min-binary} gives
\[
       F=2m(b-1)+mk(1+C)+kC(e-1)>0 .
\]
The lower bounds for $C=0,1$ are $m(k-2)$ and $2mk-2m-2k$ respectively.
Thus the $N$ vectors of $Y$ obtained by varying $p,q,v$ form a basis.
Also, each line contains exactly one cell for every triple $(r,s,u)$,
since there are $N$ triples and none can repeat.

Between this basis and the one with $r$ reversed, keeping $s,u$ fixed,
we have $F=mk(1-C)+kC(e+1)$. It vanishes precisely when $v'=v$
and $p'=1-p$. Hence
\begin{equation}\label{eq:cycle-min-flip}
 \operatorname{span}_{q}\{Y_{p,r;q,s;u,v}\}
   =\operatorname{span}_{q}\{Y_{1-p,1-r;q,s;u,v}\}.
\end{equation}
Indeed, each vector on the left is orthogonal to all vectors outside
the indicated block of the second basis, and both spans have dimension $m$.
In every line the two cells with the same $s,u$ and opposite $r$ also
obey this rule for $p,v$. The grid row and column through any cell on the left
give \emph{two distinct} orthogonal partners on the right, since these
lines meet only at the given cell. Thus each row of the $m$ by $m$
unitary transition in~\eqref{eq:cycle-min-flip} has at least two zeros.
This excludes $m=2$. If $Y$ is maximal it also excludes $m=3$, since
a singleton support would repeat a $Y$ ray.

\par\smallskip\noindent\textit{The labels on a line.}
We now have $m,k\ge3$. In a line fix $r,s$. The $k$ cells have
different $u$, so between them
\[
              F=2m(b-1)+kC(m+e-1).
\]
Equal $q$ therefore requires different $v$, and different $q$ requires
equal $v$ and opposite $p$. The latter case can occur for a pair only
when $(m-2)(k-2)=4$. Among the $k\ge3$ cells two have the same $p$,
hence the same $q$ and different $v$. A cell with another $q$ would have
to match both $v$ values. Thus $q$ is constant and all $k$ values of $v$ occur.

For fixed $r$ and different $s$ on the line, $F=2mb+kC(e-1)$.
Comparing cells with different $v$ forces different $q$ for the two
$s$ values. Comparing at equal $v$ then forces equal $p$.
Using also the rule for reversing $r$, we obtain for each line $\ell$
two permutations $\pi_\ell^0,\pi_\ell^1$ of $\ZZ_m$ and a function
$t_\ell:\ZZ_k\to\FF_2$ such that throughout $\ell$
\begin{equation}\label{eq:cycle-min-line}
             q=\pi_\ell^r(s),\qquad p\oplus r=t_\ell(v).
\end{equation}
Here $\oplus$ denotes addition modulo two. Each $v$ occurs $2m$ times
on the line.

Let $V_{r,s,p,v}$ be the span of the $Y$ vectors obtained by varying $q,u$.
They are orthonormal since $F\ge m(k-2)$ at fixed $r,s,p,v$, giving
dimension $mk$. Between this list and the one with $1-r,s'$ at the same
$p,v$, we have $F=mkB(c-1)+2k\ne0$ for every $s'$, since $m\ge3$. Hence
\[
        V_{r,s,p,v}=V_{1-r,s',p,v}^{\perp}.
\]
In particular the space is independent of $s$. By~\eqref{eq:cycle-min-flip}
it is unchanged on reversing both $p,r$. Write it as $V_{t,v}$ with
$t=p\oplus r$, so $V_{0,v}$ and $V_{1,v}$ are orthogonal complements.

\par\smallskip\noindent\textit{The last factor $k=3$.}
For fixed $v$ each value of $t_\ell(v)$ occurs on $3m$ rows and $3m$
columns, by counting the $6m^2$ words with that $v$ and bit. For $v\ne w$
all four bit pairs occur among the lines, taking rows and columns together. Balance in each coordinate gives
equal counts for complementary pairs, so a pair missing from all rows and columns would make
$t_\ell(v)\oplus t_\ell(w)$ constant. A row would then disagree at
both labels with all $3m$ columns of opposite bit at $v$. Their intersections
would require $3m$ occurrences of the third label on that row, which has
only $2m$.

For any line $\ell$ let $Z_{\ell,v}\subset V_{t_\ell(v),v}$ be the span
of its $2m$ vectors at $v$. The three $Z_{\ell,v}$ form an orthogonal
decomposition. For any distinct $v,w$ and bits $a,b$,
\begin{equation}\label{eq:cycle-min-intersection}
             \dim(V_{a,v}\cap V_{b,w})\ge m .
\end{equation}
Indeed, choose a line with bits $a,1-b$ at $v,w$. The spaces
$Z_{\ell,v}$ and $V_{b,w}$ of dimensions $2m$ and $3m$ both lie in
$Z_{\ell,w}^{\perp}$ of dimension $4m$.

\par\smallskip\noindent\textit{The four line patterns.}
Write $t_\ell=(t_\ell(0),t_\ell(1),t_\ell(2))$.
The bits at two labels $v,w$ determine the third bit. To see this,
let $a,b$ be the opposites of those two bits. The nonzero intersection in
\eqref{eq:cycle-min-intersection} is orthogonal to $Z_{\ell,v}$ and
$Z_{\ell,w}$, so lies in the third summand. Any other line with the
same two bits must therefore use the same third bit, since the two
spaces for that label are orthogonal complements.

Thus there are four patterns, and any two distinct patterns agree in
exactly one coordinate. Indeed, after adding one pattern modulo two
to all four, the others must have weight at least two, and $111$
cannot coexist with a word of weight two. For a fixed pattern $t$ let
$n_t$ count the rows of that pattern. Counting agreements with $t$
over all rows gives $3N/2=3n_t+(N-n_t)$, so $n_t=N/4$. The same holds
for columns.

For each of the four patterns put
\[
               E_t=\bigcap_{v=0}^2 V_{t(v),v}.
\]
These spaces are mutually orthogonal and each has dimension at least $m$.
Indeed, take a line of another pattern, differing from $t$ at $v,w$.
Then $V_{t(v),v}\cap V_{t(w),w}$ lies in the third summand of that
line as above, and the third bit agrees with $t$.

\par\smallskip\noindent\textit{Counting projections.}
Let $P_t$ be orthogonal projection onto $E_t$.
On every line the sum of $\|P_tY_h\|^2$ is $\dim E_t$, since the line
is a basis. For fixed $t$, deleting the rows and columns of pattern $t$
therefore leaves weight at least $(N/2)\dim E_t$.
A cell whose row and column have different patterns can contribute
nothing to this remaining weight. Indeed, the two patterns agree at the
cell's label $v$ and are the only two patterns with that bit at $v$.
If both differ from $t$, the vector lies in $V_{1-t(v),v}\perp E_t$.

Summing the remaining weights over $t$, only cells with equal row and
column patterns can contribute, and each contributes at most one by
orthogonality of the $E_t$. Consequently
\[
      \frac{N^2}{3}=2mN
      \ \le\ \frac N2\sum_t\dim E_t
      \ \le\ 4\left(\frac N4\right)^2=\frac{N^2}{4},
\]
a contradiction.

\par\smallskip\noindent\textit{The middle factor $m=3$.}
It remains to exclude $m=3$, $k\ge4$. For maximal $Y$ the two zeros in
every row of~\eqref{eq:cycle-min-flip} already give a contradiction.
We give the argument allowing repeated rays.

For each bit $r$ let $W^r_{sq}$ be the span in $Y$ obtained by fixing
$r,s,q$. At fixed $s$ these spaces are mutually orthogonal as $q$
varies. Indeed, for different $q$ and different $v$ we have
$F=3(kc-2)\ne0$. At equal $v$ use the orthonormal list defining
$V_{r,s,p,v}$ for equal $p$, and the orthogonal complements
$V_{0,v},V_{1,v}$ for opposite $p$. At fixed $q$ the spaces are likewise
mutually orthogonal as $s$ varies, since $F=6+kC(e-1)$ and opposite
$p$ at equal $v$ is again covered by the complements.
Each space contains $2k$ orthonormal vectors by fixing $u$, so its
dimension is exactly $2k$. Each row and column of this three by three
array of spaces therefore gives an orthogonal decomposition of $\CC^{6k}$.

For fixed $r$ the nine orthogonal projections $P_{sq}$ onto $W^r_{sq}$
commute. Indeed $P_{00}P_{11}P_{01}=0$ and $P_{00}P_{11}P_{02}=0$,
the latter by substituting $P_{11}=I-P_{10}-P_{12}$. Hence
$P_{00}P_{11}=P_{00}P_{11}P_{00}$ is self-adjoint. Permuting rows
and columns covers every pair in different rows and columns.
On a joint eigenvector the ones form a permutation matrix. We thus
obtain, for each bit $r$, mutually orthogonal projections $P^r_\sigma$
indexed by $\sigma\in S_3$, possibly zero, with
\begin{equation}\label{eq:cycle-min-perms}
       \sum_\sigma P^r_\sigma=I,\qquad
       W^r_{sq}=\bigoplus_{\sigma(s)=q}\operatorname{im}P^r_\sigma .
\end{equation}

Write $R_h,C_h$ for the row and column of a cell $h$, and $r_h,s_h$
for its two indicated symbols. For fixed $r$, put
$A=\pi_{R_h}^r$, $B=\pi_{C_h}^r$. Whenever $P^r_\sigma Y_h\ne0$,
\begin{equation}\label{eq:cycle-min-agree}
 \begin{cases}
  A(s_h),B(s_h),\sigma(s_h)\text{ are all equal} & (r_h=r),\\
  A(s_h),B(s_h),\sigma(s_h)\text{ are all distinct} & (r_h\ne r).
 \end{cases}
\end{equation}
The first case follows from~\eqref{eq:cycle-min-line}
and~\eqref{eq:cycle-min-perms}. In the second, expand $Y_h$ in the
opposite basis in~\eqref{eq:cycle-min-flip}. Its two zero coefficients
have distinct indices $A(s_h),B(s_h)$. Only the third index $q$ remains,
so $Y_h\in W^r_{s_h q}$ and~\eqref{eq:cycle-min-perms} gives the assertion.

\par\smallskip\noindent\textit{Uniformity of the permutations.}
Choose $h$ uniformly, then choose $\sigma$ with probabilities
$\|P^r_\sigma Y_h\|^2$. The three permutations $A,B,\sigma$ are
pairwise independent. Indeed the row and column are independent,
and on any line the conditional probability of $\sigma$ is
$\operatorname{rank}(P^r_\sigma)/N$ by the basis property.
Each permutation is also independent of the event $H=\{r_h=r\}$,
of probability $1/2$. For $A,B$ this follows by counting on a line,
and for $\sigma$ by using the bases with $r_h,s_h,u$ fixed.

For $S$ any of $A,B,\sigma$, we have $\Pr(S(s)=q)=1/3$ for all $s,q$.
For $A,B$ this follows since the $2k^2$ cells with fixed $r,s,q$ occur
$k$ at a time in the relevant lines.
For $\sigma$ it follows from~\eqref{eq:cycle-min-perms} and
$\dim W^r_{sq}=2k$. An even permutation and an odd one agree at exactly
one place, and they are the only two permutations with that image there.
Thus their probabilities sum to $1/3$ for each such pair, so the law
of $S$ is constant within each parity.

Take any two of $A,B,\sigma$, say $S,T$, with even probabilities
$\alpha,\gamma$. By~\eqref{eq:cycle-min-agree}, $S=T$ holds exactly
when $H$ occurs and their parities agree. Consequently
\[
  \frac{\alpha+\gamma-1}{3}
  =\Pr(S=T\text{ even})-\Pr(S=T\text{ odd})
  =\frac{\alpha+\gamma-1}{2}.
\]
The first equality uses independence of $S,T$ and uniformity within each parity.
For the second, on $H$ the signed indicator of equality is the number
of even permutations among $S,T$ minus one. It vanishes off $H$, and
each permutation separately is independent of $H$.
Hence each pair of even probabilities sums to one. All three are
$1/2$, so all three permutations are uniform on $S_3$.

\par\smallskip\noindent\textit{Three incompatible matchings.}
Take two copies of $S_3$, for bits $0$ and $1$. Consider the following
three bipartite graphs between them with the indicated edge sets.
\[
 \big\{(\pi_\ell^0,\pi_\ell^1):\ell\text{ a row}\big\},\qquad
 \big\{(\pi_\ell^0,\pi_\ell^1):\ell\text{ a column}\big\},\qquad
 \big\{(\sigma,\tau):P^0_\sigma P^1_\tau\ne0\big\}.
\]
Each graph has a perfect matching. In the first two, counting edges
with multiplicity gives degree $k$ at every vertex by uniformity.
In the third, all projection ranks are $k$. The direct sum of the
images for any set of left vertices is contained in the sum of the
images for its neighbors, by orthogonality to all other images on
the right. Thus Hall's condition holds in all three graphs.

For edges from different graphs, the two left permutations agree at
some position where the right ones differ, or conversely. For a row
and a column use their intersection and~\eqref{eq:cycle-min-agree}.
For a line and a projection edge $(\sigma,\tau)$, some cell $h$ on
that line has both $P^0_\sigma Y_h$ and $P^1_\tau Y_h$ nonzero.
Otherwise expanding the identity in this line basis gives
$P^0_\sigma P^1_\tau=0$. Apply~\eqref{eq:cycle-min-agree} at this cell
for both bits.

Split each side by parity. Two edges from different graphs in the
same parity block must therefore share exactly one endpoint, since
two permutations of the same parity agreeing anywhere coincide.
Choose a perfect matching in each graph. A matching has the same
number $a$ of edges in each equal-parity block and $3-a$ in each
opposite-parity block. Thus two of the three matchings have at least
two edges apiece in the same two blocks. In either block, every edge
of one must meet every edge of the other. An edge can meet at most two
disjoint edges, one at each endpoint. Hence each matching has exactly
two edges there, using the same two left and the same two right vertices.
The unmatched vertex of each parity on each side is now the same for
the two matchings. Completing them in the other two blocks forces
common edges. But edges from different graphs in one parity block share exactly one endpoint, so they cannot coincide.

\par\smallskip\noindent\textit{Sharpness.}
If $N<3^3$, some factor is $2$ and another is at most $3$, since
$2\cdot4\cdot4>27$. This proves the lower bound. In Section~\ref{sec:27} the two outputs are precisely $\xi_h$ and $\xi_{Jh}$ in suitable coordinates, with all three factors equal to three. They attain the bound.
\end{proof}

\begin{remark}\label{r:cycle-min-repetition}
The requirement to use all words matters. With three binary factors,
taking $h_{j,0}=h_{j,1}=z_j$ gives the ordinary Fourier basis indexed
by $z\in\FF_2^3$. For row $x$ and column $y$ in $\FF_2^3$ use this
basis at $z=x+y$ and the standard basis vector indexed by $x+Ty$, where
$T(a,b,c)=(b,c,a+b)$. Both $T$ and $I+T$ are invertible, so this gives
an orthogonal pair of order eight if word repetitions are allowed.
\end{remark}

\section{Proof verification and reproduction}\label{app:repro}

\subsection{The formal statement}

The Lean project in \texttt{formal/} is pinned to Lean 4.37.0 and Mathlib~\cite{Lean,Mathlib}. The predicate \texttt{QuantumLatin.IsFamily} uses an array
\[
        v\colon \{1,\ldots,r\}\times\{1,\ldots,n\}^2\longrightarrow
              \ell^2(\{1,\ldots,n\},\CC).
\]
Its four clauses require the two kinds of line bases, the product bases for distinct output indices, and
\[
        v(i,x)=z\,v(i,y)\ \Longrightarrow\ x=y
                       \quad (z\in\CC).
\]
Here $x,y$ denote cells. The internal proof uses coordinate sums. The bridge to the displayed predicate uses the fact that an orthonormal family of the full dimension is an orthonormal basis and the inner-product identity on simple tensors. The formal theorem first fixes $r\ge2$, then produces a threshold, then quantifies over \emph{all} $n$ above it.

For comparison with the proof in print, \texttt{Cycle.lean} evaluates the trace in Proposition~\ref{p:cycle} as
\[
       abc+(A-a)c+(B-b)a+(C-c)b,
\]
where $A,B,C$ are the three $n_j\delta_{j,0}$ and $a,b,c$ the corresponding $n_j\delta_{j,1}$. In the separation step the formal proof chooses a line neither perpendicular nor parallel to any of finitely many nonzero ordinary projections, and varies the phase on this line. The proof of Corollary~\ref{c:adj} only has to assemble complete arrays and arrays with one deleted cell. For scaling it uses the sufficient hypothesis $\Cfam_{r+1}(k)$. The arithmetic proof uses the larger modulus $((r+1)!)^{r+2}$, which contains high enough powers of all primes up to $r+1$. These differences do not affect the qualitative assertion.

For the explicit bound, \texttt{SieveFinite.lean} proves Lemma~\ref{l:brun} and \texttt{Effective.lean} proves Lemma~\ref{l:effective}. The file \texttt{SieveFamily.lean} combines the two and proves the inverse bound with $n\ge2^{220}$. The theorem \texttt{Effective.uniform\_hilbert} also treats the $5/114$ exponent conditional on $\mathrm{Av}(2r+1,\lceil(2r+1)^{64/15}\rceil)$ for sufficiently large $r$. The formal proof does not invoke a formalization of the Diamond--Halberstam--Richert sieve.

The file \texttt{SemanticChecks.lean} checks equivalence to a second specification that separately requires orthonormality, full linear span and injectivity into complex subspaces. Its theorem \texttt{FormalAudit.eventual\_exact} gives a threshold at least two and explicitly counts $n^2$ distinct one-dimensional subspaces in every square. The arrays of rays for distinct output indices are also distinct with the given cell labels.

The modules \texttt{Order27.lean} and \texttt{Order32.lean} certify the explicit pairs of Section~\ref{sec:small}. The former checks the cell labeling and the four projection permutations over $\FF_3$. The latter verifies the tiling lists, character formulas, recovery of rays and cancellations in the two directions of the grid. The theorems \texttt{order27} and \texttt{order32} assert \texttt{IsFamily} for these particular arrays after relabeling.

For pairs, \texttt{PairInputs.lean} proves the short bound $5639$. The field, product and weighted constructions reach every required master order from 22 explicit base arrays. In particular \texttt{complete4} proves the existence of four classical squares for every $n\ge5$ except for the two omitted orders 6 and 10. The formal proof checks the numerical bases and the incomplete middle arrays, as well as the layer and switch constructions. The arbitrary-hole interface has a separate equivalence to a statement in terms of bases, \texttt{I.iff\_hilbert}.

The file \texttt{PairCertificate.lean} gives a proof term for each of the 1285 records. The program \texttt{code/pairs/formal.py} regenerates these terms. Its correctness is unnecessary for the theorem since Lean checks the terms themselves. In each residue class, a padded weighted construction proves all orders from $N_j$ in steps of 120. The proof prepends the earlier orders one at a time until the first terms of the 120 lists are precisely $1239,\ldots,1358$. The division algorithm completes the argument. The resulting statement \texttt{FormalAudit.pairs\_exact} uses the second specification and has no design or certificate hypothesis.

On the upper-bound side, \texttt{upper\_rank} proves $3r\le n$ and \texttt{upper\_finite} proves~\eqref{eq:upper-finite}. Both are also checked in the second specification. The file \texttt{RankMaximum.lean} defines the maximum over family sizes, proves attainment for $n\ge2$ and derives $\Qmax(n)/n\to0$. Its proof uses a threshold for each fixed $k$ derived from~\eqref{eq:upper-finite}. The file \texttt{RankAsymptotic.lean} proves the rate from Section~\ref{s:concentrate}, with $300001$ in place of the bounded term for sufficiently large $n$. The second specification checks the attainable sizes, attainment and both the explicit polynomial lower bound and this asymptotic upper bound.

The file \texttt{Audit.lean} displays the definitions and the axioms of the checked theorems. Across the two audits the only axioms used are propositional extensionality, classical choice and the quotient axiom. The supplied instructions include a second kernel check of the project modules.

\subsection{Finite computations}

The package contains a Python 3 driver. At its root the following commands check the archived certificate and residual list, then rerun the finite computations with the alternative checks.
\begin{verbatim}
python3 -IB verify.py quick
python3 -IB verify.py full --cross --threads 3
\end{verbatim}
There is also a mode for each of the positive certificate, the smaller exclusions and order nine. The full run uses Python, Node.js and GNU C++17 with OpenMP. It creates its files in a temporary directory. The input archive contains no executables. The main searches are deterministic. An auxiliary comparison uses a fixed sample with seed 1933.

For order nine, \texttt{cases9.txt} contains the extracted 242 comparisons. Checking that file alone verifies only the last stage. A complete run must regenerate the initial catalog, perform all five reductions and verify the resulting profiles. The reference run of the main enumeration and reduction used GCC 13.3 with optimization level 3 on an x86-64 Linux guest with three OpenMP threads. It took about 22.5 minutes and used about 166 MiB of peak resident memory, excluding compilation and cross-checks. The catalog was complete after about 439 seconds. Run times depend on the machine. Work limits count search nodes or completions, independently of elapsed time.

As additional checks, a different enumeration of first supports, products through two $U$ steps and partner supports recovers the same $3858$ first forms, 49 connected product forms and $1\,078\,227$ comparison classes. It compares the individual classes. Direct set calculations check $12\,140\,544$ mask transformations and compare marked signatures on 128 sampled comparisons. An alternative partition test reproduces the residual counts. These checks address catalog completeness and selected implementation details. The crossing-column check is implemented separately from the solver in \texttt{order9.cpp} and verifies the recorded deletions by new searches. It uses the same mathematics, input representatives and deletion choices. The two computations could therefore share a mathematical error. The command
\begin{verbatim}
python3 -IB verify.py replay9 --threads 3
\end{verbatim}
uses the archived choices with a fresh catalog. The full command also regenerates those choices and compares the files byte for byte. The archive documents the procedures and contains hashes of the proof inputs.

\FloatBarrier
\markboth{References}{}
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{3pt plus 1pt}
\bibitem{BS}
S.~Ball and R.~Simoens,
\href{https://doi.org/10.1103/hxzf-nmpx}{\emph{Thirty-six quantum officers are entangled}},
Phys.\ Rev.\ Lett.\ \textbf{137} (2026), 050202.

\bibitem{BSlarge}
S.~Ball and R.~Simoens,
\emph{Large sets of mutually orthogonal quantum Latin squares},
\arx{2607.12933v2} (2026).

\bibitem{Donahue}
A.~S.~Donahue,
\emph{Machine-verified closure of the quantum Latin square cardinality spectrum, parity-free MCISQLS crystals (orders 7, 8, 9, 11), genus-0 quantum geometric manifold, and abelian/non-abelian MCOQLS frontiers},
Zenodo (2026), \href{https://doi.org/10.5281/zenodo.24619042}{doi:10.5281/zenodo.24619042}.

\bibitem{He}
Z.~He,
\emph{The least nonabelian input order in a quantum Latin construction},
Zenodo (2026), \href{https://doi.org/10.5281/zenodo.24806577}{doi:10.5281/zenodo.24806577}.

\bibitem{BB}
A.~R.~Booker and T.~D.~Browning,
\href{https://doi.org/10.19086/da.732}{\emph{Square-free values of reducible polynomials}},
Discrete Anal.\ (2016), Paper No.~8.
\href{https://arxiv.org/src/1511.00601v3/anc/dhr.html}{Ancillary table of sieve constants}.

\bibitem{BvR}
A.~E.~Brouwer and G.~H.~J.~van Rees,
\href{https://doi.org/10.1016/0012-365X(82)90149-2}{\emph{More mutually orthogonal Latin squares}},
Discrete Math.\ \textbf{39} (1982), 263--281.

\bibitem{DH}
H.~G.~Diamond and H.~Halberstam, with an appendix by W.~F.~Galway,
\href{https://doi.org/10.1017/CBO9780511542909}{\emph{A Higher-Dimensional Sieve Method}},
Cambridge Tracts in Mathematics 177, Cambridge University Press, 2008.

\bibitem{FK}
C.~S.~Franze and P.~H.~Kao,
\href{https://doi.org/10.1016/j.jnt.2019.09.013}{\emph{Almost-prime values of reducible polynomials at prime arguments}},
J.\ Number Theory \textbf{210} (2020), 292--312. See also \arx{1812.11280}.

\bibitem{HOS}
H.~Haanp\"a\"a, P.~R.~J.~\"Osterg{\aa}rd and S.~Szab\'o,
\href{https://doi.org/10.1142/S0218196708004743}{\emph{Small $p$-groups with full-rank factorization}},
Internat.\ J.\ Algebra Comput.\ \textbf{18} (2008), 1019--1034.

\bibitem{Han}
Y.~Han, Y.~Zang, H.~Zhang and Z.~Tian,
\emph{The existence of non-classical orthogonal quantum Latin squares},
\arx{2507.20154v1} (2025).

\bibitem{HZ}
K.~Heinrich and L.~Zhu,
\href{https://doi.org/10.1016/0012-365X(86)90070-1}{\emph{Existence of orthogonal Latin squares with aligned subsquares}},
Discrete Math.\ \textbf{59} (1986), 69--78.

\bibitem{LZC}
M.~Lv, Y.~Zhang and H.~Cao,
\emph{Orthogonal quantum Latin squares with maximal cardinality from full-rank factorizations},
\arx{2609.29070v1} (2026).

\bibitem{Mathlib}
The mathlib Community,
\href{https://doi.org/10.1145/3372885.3373824}{\emph{The Lean mathematical library}},
Proc.\ 9th ACM SIGPLAN International Conference on Certified Programs and Proofs,
ACM, 2020.

\bibitem{Lean}
L.~de Moura and S.~Ullrich,
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{\emph{The Lean 4 theorem prover and programming language}},
Automated Deduction -- CADE 28, Lecture Notes in Computer Science 12699, Springer, 2021, 625--635.

\bibitem{MV}
B.~Musto and J.~Vicary,
\href{https://doi.org/10.26421/QIC16.15-16-4}{\emph{Quantum Latin squares and unitary error bases}},
Quantum Inf.\ Comput.\ \textbf{16} (2016), 1318--1332.

\bibitem{MV2}
B.~Musto and J.~Vicary,
\href{https://doi.org/10.4204/EPTCS.287.15}{\emph{Orthogonality for quantum Latin isometry squares}},
Electron.\ Proc.\ Theor.\ Comput.\ Sci.\ \textbf{287} (2019), 253--266.

\bibitem{Rosin}
C.~D.~Rosin,
\emph{Improved lower bounds for mutually orthogonal Latin squares (MOLS) at 33 orders},
\arx{2611.16299v1} (2026).

\bibitem{Sage}
The Sage Developers,
\href{https://github.com/sagemath/sage/blob/6a8ccf05caaac271b2da4cbd3f5403535e0292e6/src/sage/combinat/designs/database.py}{\emph{SageMath, design database}},
revision \texttt{6a8ccf05caaa}, numerical data for orthogonal arrays, Latin squares and difference matrices.

\bibitem{ZZTS}
Y.~Zang, M.~Zheng, Z.~Tian and X.~Shan,
\href{https://doi.org/10.1016/j.disc.2026.115126}{\emph{A novel construction of quantum Latin square with maximum cardinality}},
Discrete Math.\ \textbf{349} (2026), 115126.
See also \arx{2508.01972}.

\bibitem{ZCone}
Y.~Zhang and H.~Cao,
\href{https://doi.org/10.1016/j.disc.2025.114863}{\emph{Quantum Latin squares with maximal cardinality}},
Discrete Math.\ \textbf{349} (2026), 114863.

\bibitem{ZC}
Y.~Zhang and H.~Cao,
\emph{Resolvable quantum Latin squares with maximal cardinality},
\arx{2608.29201v2} (2026).
\end{thebibliography}
\end{document}